\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,microtype,needspace}
\DeclareMicrotypeSet[expansion]{papertext}{encoding=T1,family=lmr}
\UseMicrotypeSet[expansion]{papertext}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks,linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black},
pdftitle={Polynomial Mahler Growth and Scaling Symmetries},pdfauthor={JiaRui Fei},pdflang={en-US}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Jac}{Jac}
\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.15em#1}}

\allowdisplaybreaks
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\introhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\DeclareMathOperator{\Newt}{Newt}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\divi}{div}

\begin{document}

\title{Polynomial Mahler Growth and Scaling Symmetries}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No.~12571038)}

\subjclass[2020]{Primary 37P05, 11R06; Secondary 14K05, 13F60}
\date{}
\dedicatory{}
\keywords{Mahler measure, Laurent phenomenon, degree growth, first integral, abelian variety}

\begin{abstract}
We study birational maps with a unipotent scaling symmetry that preserve logarithmic volume up to sign and a Krull domain of integral Laurent polynomials with units $\pm1$. We require a first integral on the quotient satisfying a Newton polytope condition, equivalent to nonnegative Kodaira dimension of the
generic fiber over the field of periodic functions.

For a Laurent orbit, bounded scaling weights characterize periodicity. If the weights have maximal degree $s>0$ in time, degree and logarithmic Mahler measure grow with exponent $2\lceil s/2\rceil$. One linear functional gives the leading Mahler coefficients of homogeneous orbits at all positive orders. For nonperiodic rational functions, projective height and degree have the same growth order in every chart. The divisor class group gives a sharp bound for the periods of their leading coefficients. For each such function, one function on the scaling quotient realizes the same exponent and both periods in every chart. For abelian torsors with affine unipotent action we describe the filtration of the function field by growth order.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\begingroup
\small
\setlength{\baselineskip}{10.25pt}
\tableofcontents
\endgroup

\section*{Introduction}

Consider the Somos--4 recurrence
\[ S_n S_{n+4}=S_{n+1}S_{n+3}+S_{n+2}^2 \]
with independent initial variables $S_0,S_1,S_2,S_3$.
It is homogeneous under $S_j\mapsto ab^j S_j$. The shift
acts on the scaling parameters by $(a,b)\mapsto(ab,b)$,
so their exponents grow linearly. How much of the growth
of $S_n$ can we read from this action?

Write $m$ for logarithmic Mahler measure and consider also
the scaling-invariant ratio $u_n=S_nS_{n+2}/S_{n+1}^2$.
In the initial variables we obtain, for some $\gamma>0$,
\[ \deg S_n\sim n^2/4,\qquad m(S_n)\sim\gamma n^2,\qquad \deg u_n\sim n^2/2,\qquad m(u_n)=O(\log(2+|n|)) . \]
Passing to the ratio doubles the leading degree coefficient
and cancels the leading Mahler term. Its projective height,
defined below, is asymptotic to $2\gamma n^2$
(Section~\ref{sec:somos}).

Hone \cite[(4.5)]{Hone} predicted quadratic Mahler growth for
Somos--4 in his study of algebraic and Mahler entropy. Under the
ring and Jacobian hypotheses below, the quadratic gap theorem
\cite{Gap} separates at most linear growth from growth at least
quadratic. For Somos--4, \cite[Example~4.4]{Gap} gives quadratic
bounds for the degree of the map and the measure of the sum of
its coordinates. Here we ask which powers of time occur for
individual functions under the same map, and how their leading
coefficients are related.

For a Laurent orbit the scaling action determines the growth
exponent. We take the largest polynomial degree of the scaling
weights in time and round it up to an even integer. For
homogeneous orbits the quotient dynamics enter the leading
Mahler coefficient through a single linear functional. In the
eight-variable mutation loop of
Section~\ref{sec:quartic}, three variables have quadratic
growth with leading Mahler coefficient $4c$. Four have quartic
growth with coefficient $c$ and the eighth has quartic growth
with coefficient $2c$, for a common $c>0$. The same ratios
hold for the degree coefficients. Proposition~\ref{prop:quartic}
also determines exactly which rational functions have at most
quadratic growth.
They form the field generated by four consecutive iterates of
one variable.

\introhead{The setting}
Let $X=\Gm^d$ be the split torus over $\Q$ with coordinates
$x=(x_1,\ldots,x_d)$. Let $F=(F_1,\ldots,F_d)$ be a birational
self-map over $\Q$ with pullback $\sigma f=f\circ F$. Throughout
we assume that its \emph{logarithmic Jacobian}
$\det((x_j/F_i)\partial F_i/\partial x_j)$ is $\pm1$.
Our ring hypothesis is that $F$ preserves a Krull domain $A$ with
\begin{equation}\label{eq:ring}
 \Z[x]\subseteq A\subseteq L=\Z[x^{\pm1}],\qquad
 \sigma A=A,\qquad A^\times=\{\pm1\}.
\end{equation}

For $f\in\Q(X)$ let $f_n=\sigma^n f$. We call $f$
\emph{periodic} if $f_q=f$ for some $q>0$. A nonzero $f$ has a
\emph{Laurent orbit} if $f_n\in L$ for all $n\in\Z$.
In particular every nonzero element of $A$ has a Laurent orbit.

Choose a basis of the character lattice of $X$, giving
monomial coordinates $(t,z)$ with $r$ coordinates in $t$.
We assume that
\begin{equation}\label{eq:skew}
 F(t,z)=(t^B R(z),g(z)),\qquad
 B\in\mathrm{GL}_r(\Z),\qquad (t^B)_i=\prod_j t_j^{B_{ij}} .
\end{equation}
For a row $\alpha$ we write $t^\alpha=\prod_i t_i^{\alpha_i}$,
and use the same convention for other tuples.
Products of tuples are coordinatewise, $R$ is a tuple of
nonzero rational functions and $g$ is the induced birational
map on the quotient $Y=\Gm^{d-r}$. Thus scaling $t$ by $a$
before applying $F$ scales the first $r$ coordinates of the
image by $a^B$ and leaves $g(z)$ unchanged. We call this action
of $\Gm^r$ a \emph{scaling symmetry}. The logarithmic Jacobian
of $g$ is also a sign.

We compute degrees in $x$ unless otherwise indicated. For a
function we take the larger of the total degrees of its coprime
numerator and denominator. For a map we use projective degree
in the chart $[1:x_1:\cdots:x_d]$. We write $a_n\ll b_n$ for
an eventual bound by a constant multiple and $a_n\asymp b_n$ for
bounds in both directions. A nonperiodic $f$ has \emph{growth
exponent} $k$ if $\deg f_n\asymp |n|^k$ as $|n|\to\infty$.
We assign exponent zero to periodic functions.

Write $\T=\{\xi\in\C:|\xi|=1\}$ and let $\mu$ be Haar probability
on $\T^d$, using the same convention in other dimensions.
For $u\in\R^d$ write $e^u\xi=(e^{u_i}\xi_i)_i$. The \emph{Ronkin
function} of $f\in\Q(X)^\times$ and its \emph{logarithmic Mahler
measure} are
\[ m_u(f)=\int_{\T^d}\log|f(e^u\xi)|\,d\mu(\xi),\qquad m(f)=m_0(f),\qquad u\in\R^d . \]
We use the same notation in monomial coordinates, transforming
$u$ by the corresponding linear map.

\introhead{Growth of a Laurent orbit}
The \emph{Newton polytope} $\Newt(P)$ of a Laurent polynomial
$P$ is the convex hull of its exponents. We require a nonzero
rational \emph{first integral} $J$ on $Y$, meaning $J\circ g=J$.
For $J=P/Q$ with Laurent polynomials $P,Q$, our condition is
\[ \Newt(Q)\subseteq\operatorname{int}\Newt(P) . \]
For a Laurent polynomial $J$ we need only check that the origin
lies in the interior of $\Newt(J)$.

Suppose $B$ is unipotent and write $N=B-I$. Expand a
nonzero Laurent polynomial as
$f=\sum_\alpha t^\alpha p_\alpha(z)$ with distinct integral
rows $\alpha$ and $p_\alpha\ne0$. A rational function of the form
$t^\alpha p(z)$ with $p\in\Q(Y)^\times$ is \emph{homogeneous}
of \emph{weight} $\alpha$. For $\alpha\ne0$ the \emph{index} $s(\alpha)$
is the largest $j$ with $\alpha N^j\ne0$. This is the polynomial
degree of $\alpha B^n$. Set $s(0)=0$ and define
\begin{equation}\label{eq:order}
 k(f)=\max_\alpha 2\left\lceil s(\alpha)/2\right\rceil .
\end{equation}
For example, indices $1$ and $2$ both give order two,
while indices $3$ and $4$ give order four.

A sequence is \emph{eventually quasipolynomial} on a tail
if it eventually agrees with a polynomial on each residue
class modulo a fixed positive integer, called a \emph{quasiperiod}.

\begin{maintheorem}\label{thm:main}
Assume \eqref{eq:ring} and \eqref{eq:skew} with $B$ unipotent.
Suppose $g$ has a first integral $J=P/Q$ with
$\Newt(Q)\subseteq\operatorname{int}\Newt(P)$.
Let $f$ have a Laurent orbit.
\begin{enumerate}
\item The degrees of $f_n$ and $F^n$ are eventually
quasipolynomial on each tail. The orbit of $f$ is periodic
if and only if $k(f)=0$.
\item If $k=k(f)>0$, there are $c_f,\gamma_f>0$ such that
\[ \deg f_n\sim c_f |n|^k,\qquad m(f_n)\sim\gamma_f |n|^k\qquad (|n|\longrightarrow\infty). \]
The two time directions have the same constants.
\item For $k>0$ and each $u$, the functions
$|n|^{-k}\log|f_n(e^u\xi)|$ have a common limit for the two
directions in $L^p(\mu)$ for $1\le p<\infty$, locally uniformly in $u$.
The scaled Newton polytopes $|n|^{-k}\Newt(f_n)$ converge in
Hausdorff distance to a common compact convex set of positive
diameter.
\end{enumerate}
Let $b$ be the largest Jordan block size of $B$, taking $b=1$
for a trivial scaling torus. If $b=1$, then $F$ has finite
order. Otherwise $\deg F^n$ and $\max_i m(\sigma^n x_i)$ are
each asymptotic to a positive constant times $|n|^{2\lfloor b/2\rfloor}$.
\end{maintheorem}

For a homogeneous Laurent orbit $t^\alpha p(z)$ of positive
exponent $k$, the leading Mahler coefficient is
\[ \gamma_{t^\alpha p}=\lambda\!\left(\frac{\alpha N^{k-1}}{k!}\right) . \]
The same linear functional $\lambda$ works for every $k$
(Proposition~\ref{prop:grading}). This is what allows us to
compare quadratic and quartic growth. Theorem~\ref{thm:main}
also applies along an infinite set of integral Laurent iterates
(Corollary~\ref{cor:times}) and in every cluster of a Laurent
phenomenon algebra with a compatible homogeneous mutation loop
(Corollary~\ref{cor:lp}).

We call a positive power $F^q$ a \emph{return}. If $B^q$ is
unipotent, we apply the theorem to that return and to
$f_a$ for $0\le a<q$. Composition with $F^{\pm a}$ shows that
the exponents agree, though the coefficients may depend on $a$.
Such a return always exists at \emph{zero entropy}, when
$\lim_{n\to\infty}(\deg F^n)^{1/n}=1$. Indeed $\deg F^n$
bounds the entries of $B^n$ up to a fixed factor, and
Kronecker's theorem then applies to its eigenvalues.

\introhead{The first integral on the quotient}
Let $K$ be the field of periodic rational functions of $g$ in
$\Q(Y)$. Let $Z$ be a smooth projective model of $\Q(Y)$
over $K$, which we call the \emph{generic fiber}. The condition
$\kappa(Z)\ge0$ means that $Z$ admits a nonzero pluricanonical
form of positive degree. A point has Kodaira dimension zero.

The \emph{support function} of $\Newt(P)$ is
$h_P(w)=\max_{\beta\in\Newt(P)}\langle\beta,w\rangle$.
Since Newton polytopes add under multiplication, we can define
the \emph{weight} of $f=P/Q$ in direction $w$ by $h_f(w)=h_P(w)-h_Q(w)$.
For integral $w$ this gives the \emph{monomial valuation}
$f\mapsto-h_f(w)$. The \emph{initial form} in direction
$w$ is the sum of the terms attaining $h_P(w)$, or the ratio
of the corresponding sums for a fraction.

\begin{maintheorem}\label{thm:criterion}
For any birational self-map $g$ of $Y$ with logarithmic Jacobian
$\pm1$, let $K,Z$ be as above. The following are equivalent.
\begin{enumerate}
\item $\kappa(Z)\ge0$.
\item There is a nonzero rational first integral $J=P/Q$ of $g$
such that $\Newt(Q)\subseteq\operatorname{int}\Newt(P)$.
\item No nonzero integral weight defines a monomial valuation
trivial on $K$.
\end{enumerate}
In this case $\kappa(Z)=0$. Given a transcendence basis of
the fixed field, one can decide the conditions by finitely many
tests on initial forms and construct $J$ when they hold.
\end{maintheorem}

Thus to apply Theorem~\ref{thm:main} we can either verify the
polytope inclusion for one first integral or determine the Kodaira dimension of $Z$.
In the proof, the inequality $h_J(w)>0$ for $w\ne0$ bounds
the orbits of integral directions on $Y$. The same inequality
allows us to construct an invariant probability from logarithmic
volume. We use the first fact for degrees and the second for
Mahler measures.

\introhead{Rational functions and changes of coordinates}
A \emph{chart} is a birational substitution $x=H(y)$ over $\Q$.
It need not respect the scaling or the logarithmic volume.
Fix a nonzero integral Laurent polynomial $C_H$ in the new
variables. We call $n$ a \emph{Laurent time with fixed denominator}
$C_H$ for $f\in\Q(X)^\times$ if $C_H(f_n\circ H)\in\Z[y^{\pm1}]$. For $C_H=1$ we simply say
\emph{Laurent time}.

Call the divisor of poles of $f$ on $A$ \emph{periodic} if some
positive power of $\sigma$ fixes it, or equivalently if each
height-one prime in its support has finite orbit.

\begin{maintheorem}\label{thm:chart}
Assume \eqref{eq:ring}. For $f\in\Q(X)^\times$ the following
are equivalent.
\begin{enumerate}
\item In some chart $f$ has infinitely many Laurent times with
a fixed denominator.
\item The divisor of poles of $f$ on $A$ is periodic.
\item There is a nonzero $C\in\Z[x]$ such that $Cf_n\in A$
for every $n\in\Z$.
\end{enumerate}
Suppose these conditions hold, $f$ is nonperiodic and $F$
satisfies the hypotheses of Theorem~\ref{thm:main}. There is
a positive even integer $k$ such that in every chart
\[ \deg(f_n\circ H)\sim c_H|n|^k,\qquad c_H>0 . \]
In each chart admitting infinitely many such times with
denominator $C_H$, we also have
\[ m(f_n\circ H)\sim\gamma_H |n|^k,\qquad \gamma_H>0 . \]
Both asymptotics hold as $|n|\to\infty$ through all integers.
Along the specified Laurent times the Newton polytopes of
$C_H(f_n\circ H)$ divided by $|n|^k$ converge to a compact
convex set of positive diameter.
\end{maintheorem}

For a fraction, the logarithms of its numerator and denominator
enter the measure with opposite signs. To measure both, consider a
rational map $\Psi=[p_0:\cdots:p_m]$ over $\Q$ to projective space. We
use a \emph{reduced tuple} of integral polynomials, with no common
nonunit factor in $\Z[x]$, omitting zero entries. Its maximum
total degree is $\deg\Psi$. Define its \emph{height} by
\[ \mathcal H_x(\Psi)=\int_{\T^d}\log\max_i |p_i(\xi)|\,d\mu(\xi) . \]
This is the projective height over the rational function field
with the canonical metrics \cite[Example~4.3]{BPS}. Coprimality
makes the finite contributions vanish away from the hyperplane
at infinity, which itself has height zero. For $f=p/q$ with $[p:q]$ reduced, Jensen's formula gives
$\mathcal H_x(f)=m(p+v q)$ with one extra variable $v$.
We call $\Psi$ \emph{periodic} if $\Psi\circ F^q=\Psi$ for some $q>0$.

Let $T_A$ be the action of $\sigma$ on
$C_A=\mathrm{Cl}(A)\otimes_{\Z}\Q$, the rational divisor class
group of $A$. Under the hypotheses of Theorem~\ref{thm:main}
this space is finite dimensional and $T_A$ is quasi-unipotent,
that is, some power is unipotent (Proposition~\ref{prop:lift}).
For $k\ge2$ define $\rho_k$ to be the least common multiple of
the orders of those eigenvalues of $T_A$ with a Jordan block
of size at least $k$. We take the empty least common multiple
to be one.

\begin{maintheorem}\label{thm:fraction}
Under the assumptions on $F$ in Theorem~\ref{thm:main} the degrees
of $\Psi\circ F^n$ are eventually quasipolynomial on each
tail in the original coordinates, with a common quasiperiod for
all $\Psi$. For every nonperiodic $\Psi$ there is a positive
even exponent $k\le 2\lfloor b/2\rfloor$, where $b$ is as in
Theorem~\ref{thm:main}.
\begin{enumerate}
\item There is a positive integer $q$, independent of $\Psi$
and the chart, with the following property. In each chart,
for each $0\le a<q$, write $\Psi_{j,a}=\Psi\circ F^{qj+a}\circ H$.
Then
\[ \deg\Psi_{j,a}\sim c|j|^k,\qquad \mathcal H_y(\Psi_{j,a})\sim\delta |j|^k,\qquad c,\delta>0 . \]
For the reduced tuple the Newton polytopes divided by $|j|^k$
converge. At least one entry has both a limiting polytope of
positive diameter and a positive leading Mahler coefficient.
The logarithms of the absolute values of the entries divided
by $|j|^k$ converge as in Theorem~\ref{thm:main}(3).
All limits agree for the two signs of $j$ at fixed $a$.
\item For a nonperiodic $f\in\Q(X)^\times$, take the exponent $k$
of $[f:1]$. In every chart $|n|^{-k}\log|f_n\circ H|$ converges
as in Theorem~\ref{thm:main}(3) along the full sequence.
In particular
\[ m(f_n\circ H)=\gamma |n|^k+o(|n|^k) \]
with $\gamma$ possibly zero or negative. For fixed
$f\in\Q(Y)^\times$ this measure is $O_H(\log(2+|n|))$.
\item At exponent $k$ we can take $q=\rho_k$ in (1), and
$q=\rho_2$ works for all exponents. For each nonperiodic
$\Psi$ there is a fraction in $\Q(Y)$ with the same exponent
and the same least periods in every chart, for degree, for
height and for all the limits in (1) together. A family of
at most $\dim C_A$ such fractions suffices to determine the
least common periods for all $\Psi$ simultaneously.
\end{enumerate}
\end{maintheorem}

The quasiperiod controls exact degrees in the original
coordinates. It may exceed the step for the leading terms,
as for Somos--4. Only Jordan blocks of size at least two
can affect the latter step. In particular step one suffices
if $T_A$ is unipotent or has finite order.

Both bounds are sharp. At any positive exponent $k$ that
occurs, and for any $\ell\ge2$, Section~\ref{sec:sharp}
constructs a system with $\rho_k=\rho_2=\ell$ and a fraction
of exponent $k$ whose leading degree and height coefficients
both have least period $\ell$ in one chart
(Proposition~\ref{prop:sharp}).

We compute $k$ by \eqref{eq:order} on a larger torus with one
extra variable for each independent divisor class of $A$.
Section~\ref{sec:least} determines the least common step by
the action on a quotient of a subspace of $C_A$. If only a
power of $B$ is unipotent, the quasipolynomiality and part~(1)
still hold with $b$ computed for that power.

For the functions of Theorem~\ref{thm:chart}, part~(1) holds
with $q=1$ in every chart. The key to positivity is that the
zeros and poles on any dense open already account for the full
growth (Corollary~\ref{cor:zeros}). At Laurent times only
zeros contribute off the zero set of $C_H$.

\Needspace{11\baselineskip}
\introhead{The abelian case}
A \emph{torsor} under an abelian variety becomes the variety
itself upon choosing a geometric origin. An \emph{affine automorphism}
is a group automorphism followed by a translation. Its linear
part is independent of the choice of origin.

\begin{maintheorem}\label{thm:abelian}
Assume \eqref{eq:ring} and \eqref{eq:skew}. Suppose $Z$ is a
torsor under a positive-dimensional abelian variety $C$ and
some return fixing $K$ acts on $Z$ by an affine automorphism
with unipotent linear part $I+M$. Let $p$ be the least positive
integer with $M^p=0$. For $0\le j\le p$, write $M^jC$ for the
image of $M^j$ and $Z/M^jC$ for the quotient torsor under
$C/M^jC$.
\begin{enumerate}
\item Some power of $B$ is unipotent with largest Jordan block
of size $2p$ or $2p+1$. On $\Q^{1\times r}$ modulo the span of
weights of periodic homogeneous functions, its largest
block has size $2p$. In particular
\[ \deg F^n\asymp \max_i m(\sigma^n x_i)\asymp |n|^{2p} . \]
On the progressions of a suitable return both quantities have
positive leading coefficients and Theorem~\ref{thm:main}
applies to every Laurent orbit.
\item For any return fixing $K$ and acting on $Z$ with unipotent
linear part, the limits in Theorem~\ref{thm:fraction}(1)
hold with step one for the iterates of that return.
\item The positive growth exponents of rational functions are
precisely $2,4,\ldots,2p$. For $0\le j\le p$ let
\[ \mathcal F_j=\{f\in\Q(X):\deg f_n=O((1+|n|)^{2j})\}, \]
including zero. Then $\mathcal F_j$ is relatively algebraically
closed in $\Q(X)$ and is a purely transcendental extension
of $\mathcal F_j\cap K(Z)=K(Z/M^jC)$, generated by homogeneous
functions. We identify the function field of the quotient
with its pullback to $Z$.
\end{enumerate}
\end{maintheorem}

Every positive even order through $2p$ already occurs on the
quotient. In Section~\ref{sec:picard} we determine the weights
in $\mathcal F_j$ from divisor classes on $Z$. To test an
individual function we use divisors themselves, since a
principal divisor can move even though its class is zero
(Proposition~\ref{prop:abfraction}).

With a first integral in hand, the reader can go directly to
Sections~\ref{sec:degree} and~\ref{sec:mahler} for the proof
of Theorem~\ref{thm:main}. Section~\ref{sec:criterion} proves
the geometric criterion. Sections~\ref{sec:chart}
and~\ref{sec:height} treat changes of chart and rational maps.
Section~\ref{sec:picard} proves Theorem~\ref{thm:abelian}.

\section{The first integral criterion}\label{sec:criterion}

The field $K$ of periodic functions is the relative algebraic
closure of the fixed field in $\Q(Y)$. Indeed a periodic function
satisfies its orbit polynomial, while the orbit of an algebraic
element is contained in a finite set of conjugates. The field $K$ is finitely generated. Indeed, extend a
transcendence basis of $K$ to one of $\Q(Y)$. The finite
degree of $\Q(Y)$ over the resulting rational field bounds
the degree of $K$ over its own rational subfield. A single
power of $g$ therefore fixes $K$ pointwise.
The extension $\Q(Y)/K$ is regular in characteristic zero.
In particular $Z$ is geometrically integral.

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Write $l=\dim Y$ and $\Omega=\bigwedge_{i=1}^l d\log z_i$.
When $l=0$ the assertions hold with $J=1$. Assume $l>0$.
Dividing $\Omega$ by a nonzero rational top form on $K/\Q$
gives a rational top form $\omega$ on $Z/K$ through the
determinant of the exact sequence of differentials.
It suffices to test (3) on primitive weights.

\step{The poles of the relative form}
We claim that $\omega$ is regular if and only if (3) holds.
A monomial valuation trivial on $K$ is divisorial over $K$.
Indeed its residue field contains $K$ and has transcendence
degree $l-1$ over $\Q$, hence transcendence degree
$\dim Z-1$ over $K$. In a monomial basis with one uniformizer
and the remaining coordinates of value zero, $\Omega$ has a
simple pole. The orders of $\Omega$ and $\omega$ agree. To see
this, complete a transcendence basis of $K/\Q$ to one of the
residue field and lift the additional elements to units. Their
differentials together with that of the uniformizer give a
relative basis at the generic point of the divisor. Adjoining
the differentials from $K$ gives an absolute basis, and the
chosen base form differs from their wedge by a unit. Thus
$\omega$ has a pole on a smooth birational model. A regular form on
the smooth proper variety $Z$ could not acquire such a pole.

Conversely, suppose that $\omega$ has a pole at a prime of $Z$.
Some character must have nonzero order there. In a suitable monomial
basis the orders are $(a,0,\ldots,0)$ with $a>0$. The valuation
is trivial on $K$, so the same comparison of absolute and
relative orders applies. The only possible pole is simple, with residue
$a\bigwedge_{i>1}d\log\bar z_i$. A pole forces the last $l-1$
residues to be algebraically independent. No lowest terms in a
Laurent polynomial can then cancel, so this is a monomial
valuation. This is the monomial description of the valuations in
\cite[Lemma~1.8]{GHK}.

\step{Pluricanonical forms}
After a power the map fixes $K$ and preserves $\omega$.
By the finiteness theorem of Nakamura--Ueno and Deligne
\cite[Theorem~2.10]{FG}, a further power acts trivially on
$H^0(Z,mK_Z)$ for each fixed $m>0$. The result applies over
$K$ by embedding the finitely generated field in $\C$ and
extending scalars. Thus the ratio of any nonzero section to
$\omega^m$ belongs to $K$, by the definition of $K$.
If a section exists, $\omega$ is regular. Conversely, if $\omega$
is regular, all positive plurigenera equal one. This proves
the equivalence of (1) and (3).

\step{Constructing one first integral}
Condition (2) says exactly that $h_J(w)>0$ for every $w\ne0$,
so it implies (3). For the converse, choose a transcendence
basis $J_1,\ldots,J_a$ of the fixed field over $\Q$.
Subdivide weight space into finitely many relatively open
rational cones on which the maximizing faces of their numerators
and denominators are fixed and each $h_{J_i}$ has constant sign.
On a nonzero cone where all these values vanish, consider the
ratios of the corresponding face polynomials.

If the ratios are algebraically independent, any integral weight
in the cone gives a valuation trivial on $\Q(J_1,\ldots,J_a)$
and hence on its algebraic extension $K$. Otherwise a nonzero
polynomial relation $D$ between the ratios gives a nonzero
invariant $D(J_1,\ldots,J_a)$ of strictly negative weight on
the entire cone. These alternatives can be distinguished by
elimination. Under (3) we therefore obtain a finite list of
invariants with no common zero of their weights off the origin.
Adjoin their reciprocals. A generic rational linear combination
has weight equal to the maximum of the weights, since after
clearing denominators we need only avoid finitely many cancellations
of coefficients. This gives (2).
\end{proof}

For example, take $g$ to be the identity on a two-dimensional
torus. Both elements of the transcendence basis $1+z_1,1+z_2$
have weight zero at $(-1,-1)$, but their initial forms are both
$1$. Subtracting $1$ from the first element gives a function
of weight $-1$. Thus vanishing on a transcendence basis need
not imply that the valuation is trivial on the field.

\section{Degree growth and boundary orders}\label{sec:degree}

Two facts about the boundary of the torus enter the proof of
Theorem~\ref{thm:main}. Orders at the boundary force the degree
to have even growth exponent. The orders at primes with infinite
orbit give the lower bound for the Mahler measure.

We use the description of a Krull domain as the intersection of
its discrete valuation rings at height-one primes, with only
finitely many nonzero orders on each nonzero element of its
fraction field. We write $\divi_A f$ for the corresponding
principal divisor and let $\sigma$ act on divisors by transport
of primes. In particular $\divi_A(\sigma f)=\sigma\divi_A f$.

A \emph{boundary prime} is a height-one prime $P$ of $A$
containing some $x_i$. Write $v_P=(\ord_P x_i)_i$.
There are finitely many such primes.
Since inverting the $x_i$ gives $L$, we identify the remaining
height-one primes with the primes of $L$ of height one.
These are the rational primes and the primitive equations
of prime divisors of $X$ over $\Q$, up to Laurent units. All the $v_P$ together
span $\R^d$, since an integral character annihilating them
has trivial divisor and hence is a sign.

For a fixed nonzero rational function, the orders of its iterates at
rational primes in $L$ are uniformly bounded and vanish
outside a fixed finite list. Indeed the prime over $\ell$
belongs to the finite invariant support of $\divi_A\ell$.
Since distinct rational primes are coprime, these supports
are disjoint. Only finitely many contain a prime occurring
in the divisor of the function.

Let $V$ be the span of the $v_P$ for boundary primes of infinite
orbit. The lattice $V^\perp\cap\Z^d$ consists exactly of the
periodic characters. Indeed a function has periodic divisor if
and only if all its orders on infinite orbits vanish, and a power
fixing its divisor fixes the function up to sign. Choose
characters $y$ forming a basis of this lattice. We call the
remaining characters in a completion of $y$ to a basis
\emph{moving coordinates}. For $Q\in L\setminus\{0\}$ write
$d_V(Q)$ for the maximum norm of its exponents in the moving
coordinates. This is comparable to $\sup_{w\in V,\|w\|\le1}|h_Q(w)|$.

\subsection{The action on weights}
Let $T_F=(h_{F_i})_i$. The logarithmic Jacobian condition gives
$h_{\sigma Q}=h_Q\circ T_F$ for nonzero rational $Q$
\cite[\S1]{Gap}. Indeed on each full-dimensional cone of
linearity the matrix of leading exponents has determinant
$\pm1$, so generic weights remain generic. The same rule for
the inverse gives $T_F^{-1}=T_{F^{-1}}$. We call
$h_Q(w)+h_Q(-w)$ the \emph{width} in direction $w$ when
$Q$ is Laurent.

\begin{proposition}\label{prop:degree}
Under the assumptions on $F$ in Theorem~\ref{thm:main}, for every
Laurent orbit $f$ the degrees of $f_n$ are eventually
quasipolynomial on each tail and
\[ 1+\deg f_n\asymp 1+d_V(f_n)\asymp (1+|n|)^{k(f)} . \]
\end{proposition}
\begin{proof}
A term $Q=t^\alpha p_\alpha(z)$ of $f$ has a Laurent orbit, since
distinct weights remain distinct under $B^n$ and we can extract
their coefficients in $L$. For an integral weight $(a,w)$ on
$(t,z)$ the induced weight map is
\[ (a,w)\longmapsto (Ba+c(w),G(w)),\qquad c=(h_{R_i})_i,\quad G=(h_{g_i})_i . \]
The first integral satisfies $h_J\circ G=h_J$, and the strict
polytope inclusion gives $h_J(w)\gg\|w\|$. The integral orbit of $w$ is bounded and
therefore periodic, since $G$ is invertible on the lattice.
After one period the action on the first coordinate is affine
with unipotent linear part. Thus $h_{Q_n}(a,w)$ is polynomial
of degree at most $s(\alpha)+1$ on each residue class of the
period, for all signed times. Here we used the binomial
expansion of the unipotent matrix and the periodicity of
$h_{p_\alpha}(G^n w)$.

At $-v_P$ the support value is bounded below by
$-\ord_P Q_n$, uniformly bounded by the divisor of $Q$.
The width $h_{Q_n}(-v_P)+h_{Q_n}(v_P)$ is nonnegative.
On each residue the polynomial $h_{Q_n}(-v_P)$ and the width
therefore have even degree if nonconstant. Since the boundary
vectors span, all exponents are $O((1+|n|)^{k(Q)})$.
Conversely the $t$-weight $\alpha B^n$ has size
$\gg |n|^{s(\alpha)}$ for $\alpha\ne0$. If $s(\alpha)>0$, on each class of a common period some
support at $-v_P$ or some width must therefore have degree
at least $s(\alpha)$, hence at least $k(Q)$. This proves the full degree bound.
For sums the supports are disjoint in the $t$-weights.
Let $\one$ be the vector of ones and $e_j$ the standard basis
vectors. For a list of Laurent coordinates with $1$ adjoined,
the projective degree is the maximum support at $\one$ plus
the sum of the maximum supports at $-e_j$ in the original chart.
Indeed the latter supports are the exponents of the smallest
common monomial denominator. Finite maxima of polynomials are
eventually polynomial on either tail.

\step{The moving coordinates}
Let $k=k(Q)>0$. Choose $q$ such that $\sigma^q$ fixes the
periodic characters and $G^q$ fixes the quotient projections
of all directions $\pm v_P$. On each residue class modulo $q$
some $w=\pm v_P$ gives a polynomial $h_{Q_n}(w)$ of degree $k$,
by the preceding argument. The difference $T_F^q w-w$ lies in
$V$ because it pairs to zero with every periodic character.
Hence on this class
\[ |n|^{k-1}\ll |h_{Q_{n+q}}(w)-h_{Q_n}(w)| =|h_{Q_n}(T_F^q w)-h_{Q_n}(w)|\ll d_V(Q_n) . \]
The last bound follows by taking the maximum over the exponents
of $Q_n$. Since the infinite-orbit boundary vectors span $V$,
the supports at their negatives and the widths in these
directions control $d_V(Q_n)$. One of these polynomials must
have degree at least $k-1$. That degree is even, so it is $k$.
For a sum take a term of maximal order and use disjointness
of the supports.
\end{proof}

\subsection{A lower bound from two iterates}
We apply the boundary estimates of \cite[\S3]{Gap} to a single
Laurent orbit. Measuring at two nearby times suffices to
detect its degree in the moving coordinates.

\begin{lemma}\label{lem:two}
There is a positive integer $h$ depending only on $F,A$ such
that every Laurent orbit satisfies
\[ d_V(f_n)\ll_f 1+m(f_n)+m(f_{n+h}) \qquad(n\in\Z). \]
\end{lemma}
\begin{proof}
If $V=0$ there is nothing to prove.
Take $h$ fixing the periodic characters and periodic boundary
primes, large enough that no infinite-orbit boundary prime meets
the boundary again at any nonzero multiple of $h$. Write $T=T_F^h$.
By \cite[Lemma~3.2]{Gap} the vectors $-v_P,T(-v_P)$ for the
infinite-orbit boundary primes positively span $V$.
If $D=d_V(f_n)$ is large, subadditivity gives a $P$ and an
$i\in\{n,n+h\}$ with $b=h_{f_i}(-v_P)\gg D$. The moving widths
of $f_i$ are $O(D)$ by the same composition rule, since $T$
preserves $V$.

The order of $f_i$ at $P$ is zero for all sufficiently large
$|i|$, as $\sigma$ permutes the primes and $\divi_A f$ has finite
support. In the adapted monomial basis of \cite[Lemma~3.3]{Gap},
write the moving coordinates as $(v,w)$ with
$\ord_P v=a>0$ and $\ord_P w_i=0$. For the expansion
$f_i=\sum_j c_j(y,w)v^j$ that lemma gives
\[ 0=\ord_P f_i=\min_{c_j\ne0}\{\ord_H c_j+aj\} , \]
where $H$ is a fixed Laurent prime of positive width in one
of the $w$ variables. Thus $H^b$ divides the coefficient of
the lowest power $v^{-b/a}$. This use of the order formula
only requires $f_i\in L$. The multiplicity $c$ of $H$ in
$f_i$ is bounded by the largest absolute order in $\divi_A f$.
After division by $H^c$, the lowest coefficient still contains
$H^{b-c}$ and widths cannot increase. Since $b-c\ge b/2$ for
large $b$, the face estimate \cite[Lemma~3.4]{Gap} gives
$m(f_i/H^c)\gg b$. Integral Laurent factors have nonnegative
measure. Bounded $D$ and the finitely many exceptional times
are absorbed in the constant.
\end{proof}

\section{Leading logarithms and Mahler measure}\label{sec:mahler}

For a single weight the logarithm of an iterate is a weighted
ergodic sum plus a monomial term. The mean ergodic theorem
determines its term of highest possible degree. When this term
vanishes, compactness identifies the limit one degree lower.

We first replace the first integral hypothesis by a condition on
an invariant probability.
On a complex torus of dimension $l$ let $\rho_a$ be the
probability with independent uniform angles and radial density
proportional to $\exp(-a\sum_i |u_i|)$ in logarithmic radii $u$,
where $a>0$. We use the following hypothesis on the quotient.
\begin{equation}\label{eq:measure}
 \text{$g$ preserves a probability $\nu$ equivalent to $\rho_a$,
 with $d\nu/d\rho_a\in L^{1+\epsilon}(\rho_a)$ for some $a,\epsilon>0$.}
\end{equation}
Invariance concerns the full-measure sets where all iterates
are defined. No ergodicity is assumed.

\begin{lemma}\label{lem:prob}
A first integral as in Theorem~\ref{thm:criterion}(2) implies
\eqref{eq:measure}.
\end{lemma}
\begin{proof}
Write $J=P/Q$. For a fixed finite support, every polynomial $H$
on the unit torus with largest coefficient of modulus one satisfies
$\int |H|^{-\delta}\,d\mu\le C$ for some $\delta>0$ independent
of the coefficients. In one variable this follows by factoring,
normalizing a linear factor at a root $\beta$ by $\max(1,|\beta|)$
and applying H\"older's inequality. The scalar left after normalization
is at least $2^{-D}$ in modulus for degree at most $D$, by expanding
the product. Each normalized factor has bounded inverse moment
of every order less than one. In several variables integrate
successively, each time using the coefficient containing a chosen
largest monomial.

Logarithmic volume, the product of Lebesgue measure in log radii
and Haar probability in angles, is invariant under $g$. Multiply
it by $(1+|J|)^{-\delta/2}$. On a torus of log radius $u$ the
angular mean of the square of this density is
$\ll\exp(-\delta h_J(u))$, by the preceding estimate for $P$
and the trivial upper bound for $Q$. Since $h_J(u)\gg\|u\|$,
the resulting measure is finite and has square-integrable density
relative to $\rho_a$ for $a$ sufficiently small. Normalize it.
We use this particular probability whenever $J$ is given.
\end{proof}

\subsection{Compactness of logarithms}
We write $\Log x=(\log|x_i|)_i$.
For a Laurent polynomial $P$ with complex coefficients let $D(P)$
denote the maximum sup norm of its exponents.

\begin{lemma}\label{lem:compact}
Let $P_j$ be nonzero Laurent polynomials in a fixed number of
variables, with $D(P_j)=O(b_j)$, $b_j\ge1$. Suppose that for some
real constants $c_j$ one has $|m(P_j)-c_j|=O(b_j)$.
Then $b_j^{-1}(\log|P_j(e^u\xi)|-c_j)$ is relatively
compact for locally uniform convergence in $u$
with values in angular $L^p$, for every $1\le p<\infty$.
Convergence in measure on compact subsets of the complex torus
determines the limit on every torus of fixed radii. Relative
compactness also holds in $L^p$ of any probability as in
\eqref{eq:measure}. One can replace $m(P_j)$ in the hypothesis by
the mean of $\log|P_j|$ against such a probability.
\end{lemma}
\begin{proof}
In one variable the centered logarithm of a linear factor at
$\beta\ne0$ has Fourier expansion
\[ -\sum_{m\ge1}e^{-m|u-\log|\beta||}\cos(m(\theta-\arg\beta))/m . \]
It has bounded $L^p$ norm for each finite $p$, by the inverse
moment estimate above. A change of at most $\eta\le1$ in angle
or log radius gives a difference whose squared $L^2$ norm is at most
$C\sum_{m\ge1}m^{-2}\min(1,m\eta)^2\ll\eta$.
The mean changes by at most $\eta$. Factor in one coordinate,
holding the others fixed, and include the monomial shift.
Summing over at most $2D(P)$ roots gives an $L^2$ modulus
$O(D(P)\sqrt\eta)$ in that coordinate. By successive angular
averaging and Jensen's formula we also obtain
\begin{equation}\label{eq:center}
 \|\log|P(e^u\xi)|-m(P)\|_{L^p(\mu)}
       \ll_p D(P)(1+\|u\|) .
\end{equation}
Indeed the difference from the angular mean telescopes into
conditional centered terms, and the mean changes by at most
$D(P)\sum |u_i|$.

The angular translation estimate gives compactness in $L^2$
at each radius by the Fr\'echet--Kolmogorov criterion. Equicontinuity
in the radii gives compactness on compact sets of radii. Interpolation
using \eqref{eq:center} gives the assertion for every finite $p$.
In particular a change of log radius of size $\eta\le1$
changes the logarithm in angular $L^p$ by $O_p(D(P)\eta^{c_p})$
for some $c_p>0$, locally uniformly in the radii.
Continuity determines the representative at every radius from
its values at almost every radius. Exponential decay of the radial
density and H\"older's inequality give the assertions for $\nu$,
including the change of centering.
\end{proof}

For integral $P$ we will also use
\begin{equation}\label{eq:jensen}
 h_P(u)\le m_u(P)\le h_P(u)+\log\|P\|_1,\qquad
 \log\|P\|_1\le m(P)+O(D(P)),
\end{equation}
where $\|P\|_1$ is the sum of the absolute coefficients. To obtain
the lower bound expose a maximizing vertex along an integral
direction and apply Jensen's formula on the corresponding circles.
The vertex coefficient has modulus at least one. The coefficient
bound follows successively in each variable by expanding the
linear factors, as in \cite[\S2]{Entropy}.

\step{Convergence in charts}
We will use two consequences of Lemma~\ref{lem:compact}.
Let $M_n\to\infty$ and $\deg P_n=O(M_n)$ for nonzero rational
functions $P_n$. If $M_n^{-1}\log|P_n|$ converges locally in
measure for complex volume to an almost everywhere finite
function, it converges in angular $L^p$ at every radius,
locally uniformly in the radii, for $1\le p<\infty$. Indeed
center the numerator and denominator logarithms separately
at their means. The normalized differences are precompact,
and convergence in measure bounds the difference of the
normalized means. Continuity in the radii determines every
subsequential limit. The same argument applies after a fixed
birational substitution, by change of variables on the open
of isomorphism and the degree bound under composition.

If the $P_n$ are integral Laurent polynomials, their scaled
Newton polytopes converge as well. Write
$M(u)=\lim M_n^{-1}m_u(P_n)$. The polytopes are bounded at this
scale and \eqref{eq:jensen} gives $\log\|P_n\|_1=O(M_n)$.
For the support function $h$ of any subsequential limit,
$0\le M(bw)-bh(w)\le C$ for $b>0$. Thus
\begin{equation}\label{eq:slope}
 h(w)=\lim_{b\to\infty} M(bw)/b .
\end{equation}

\subsection{A homogeneous orbit}
Write $Q=t^\alpha p(z)$ and suppose $Q_n=\sigma^n Q\in L$ for all
$n\in\Z$. Use the unitary operator $U\psi=\psi\circ g$ on
$L^2(\nu)$ and let $\Pi$ be orthogonal projection onto its fixed
space. Set $s=s(\alpha)$ and write
\[ l=\log|p|,\qquad d_j=\alpha N^j\Log R,\qquad S_j(n)=\sum_{i=0}^{n-1}\binom{n-1-i}{j}U^i . \]
For $n<0$ the sum means the negative of the sum from $i=n$ to
$-1$, with polynomial binomial coefficients. The functions $l,d_j$
belong to $L^2(\nu)$ by \eqref{eq:center}. Iterating \eqref{eq:skew}
gives, for $a=\Log t$,
\begin{equation}\label{eq:sum}
 \log|Q_n|=\alpha B^n a+L_n,\qquad
 L_n=U^n l+\sum_{j=0}^s S_j(n)d_j .
\end{equation}

\begin{lemma}\label{lem:compactstep}
As $n\to\pm\infty$,
\[ n^{-s-1}L_n\longrightarrow \Pi d_s/(s+1)!\quad\text{in }L^2(\nu) . \]
If $\Pi d_s=0$ and $s>0$, then
\begin{equation}\label{eq:residual}
 (I-U)L_n/n^s\longrightarrow d_s/s!,\qquad
 \Pi L_n/n^s\longrightarrow\Pi d_{s-1}/s!
\end{equation}
in the same space. For $s=0$ and $\Pi d_0=0$, both $(I-U)L_n$
and $\Pi L_n$ are bounded there.
\end{lemma}
\begin{proof}
The identities
\[ S_0(n)(I-U)=I-U^n,\qquad S_j(n)(I-U)=\binom nj I-S_{j-1}(n)\quad(j\ge1) \]
follow by telescoping. Thus $S_j(n)/n^{j+1}$ converges strongly
to $\Pi/(j+1)!$. Indeed this holds on the fixed space by
summation, and on $\operatorname{im}(I-U)$ by the identities.
Their sum is dense and the normalized operators are uniformly
bounded for either sign of $n$. Substituting in \eqref{eq:sum}
gives all the claims.
\end{proof}

For a homogeneous Laurent orbit $Q=t^\alpha p(z)$ of positive
exponent $k=k(Q)$ define
\begin{equation}\label{eq:leadweight}
 \eta(Q)=\frac{\alpha N^{k-1}}{k!} .
\end{equation}

\begin{proposition}\label{prop:normal}
Assume \eqref{eq:ring}, \eqref{eq:skew} and \eqref{eq:measure},
with $B$ unipotent. If $k(Q)=0$ the homogeneous Laurent orbit
of $Q$ is periodic. If $k=k(Q)>0$, its normalized logarithms
converge in angular $L^p$ for all finite $p\ge1$, locally
uniformly in the radii, and $|n|^{-k}\Newt(Q_n)$ converges
in Hausdorff distance. With $\eta=\eta(Q)$, the common limiting
logarithm is given almost everywhere by
\begin{equation}\label{eq:homlimit}
 \Phi_Q(t,z)=\eta N\Log t+H_\eta(z)+\Pi(\eta\Log R)(z),
 \qquad (I-U)H_\eta=\eta N\Log R,\quad \Pi H_\eta=0 .
\end{equation}
\end{proposition}

\begin{proof}
Let $H_n=1+D(Q_n)+m(Q_n)$, using the monomial basis $(t,z)$
for $D$. Whenever $H_n=O(b_n)$ along a sequence with $b_n\to\infty$,
Lemma~\ref{lem:compact} gives precompactness of $L_n/b_n$,
including in $L^2(\nu)$. Here $L_n$ is the logarithm of the
Laurent coefficient of the single weight $\alpha B^n$.

\step{Detecting a vanishing limit}
If in addition $\alpha B^n/b_n\to0$ and $L_n/b_n\to0$ in
$L^2(\nu)$, the normalized logarithms tend to zero at every
radius. The lower bound in \eqref{eq:jensen} at both signs of
the coordinate directions gives $D(Q_n)=o(b_n)$, and at the
unit torus we get $m(Q_n)=o(b_n)$. We will use this with
$b_n=H_n$ to obtain a contradiction.

By Lemma~\ref{lem:compactstep}, $H_n=O((1+|n|)^{s+1})$.
Indeed, on a subsequence with $H_n/|n|^{s+1}\to\infty$,
both terms of \eqref{eq:sum} divided by $H_n$ would tend to
zero. Hence at scale $|n|^{s+1}$ the convergence in
Lemma~\ref{lem:compactstep} passes to every fixed radius.

\step{Parity}
If $s$ is even, the two limits at this scale are opposite.
The two limiting means at log radius zero are nonnegative, so
both vanish. At each $-v_P$ they are again nonnegative by
\eqref{eq:jensen} and $h_{Q_n}(-v_P)\ge-\ord_P Q_n$,
since the orders are bounded independently of $n$.
Thus the normalized supports at $-v_P$ tend to zero. The
limits of the means at $v_P$ are now nonnegative as well,
since widths are nonnegative. The boundary vectors span, so
$H_n=o(|n|^{s+1})$. By \eqref{eq:center} we have $\Pi d_s=0$.

\step{One degree lower}
Whenever $\Pi d_s=0$ we claim $H_n=O((1+|n|)^s)$.
Otherwise take a subsequence with $H_n/(1+|n|)^s\to\infty$
and $L_n/H_n$ convergent in $L^2(\nu)$. The limit lies in
$\ker(I-U)$ and has zero projection onto that space, by
Lemma~\ref{lem:compactstep}. Thus it vanishes, contradicting
the choice of scale. If $s=0$, bounded exponents and the
coefficient bound in \eqref{eq:jensen} leave only finitely
many integral Laurent polynomials, proving periodicity.

Still assuming $\Pi d_s=0$, suppose $s>0$. Then $L_n/n^s$
is precompact. The two
limits in \eqref{eq:residual} determine every accumulation
point uniquely, since $\ker(I-U)\cap\ker\Pi=0$. Hence
$L_n/n^s$ converges. If $s$ were odd, the two limits of
$|n|^{-s}\log|Q_n|$ would be opposite. The same boundary
argument would give $D(Q_n)=o(|n|^s)$, impossible since
$\alpha N^s\ne0$.

For odd $s$ we have $k=s+1$, $\eta N=0$ and $H_\eta=0$.
Lemma~\ref{lem:compactstep} gives the limit $\Pi d_s/(s+1)!$.
For even $s>0$ we have $k=s$, and \eqref{eq:residual} gives
the two defining identities for $H_\eta$ after subtracting
$\Pi d_{s-1}/s!$ from the limit of $L_n/n^s$. The monomial
term contributes $\eta N\Log t$. This proves
\eqref{eq:homlimit} in both cases. Lemma~\ref{lem:compact}
and \eqref{eq:slope} give the asserted angular and polytope
limits.
\end{proof}

\subsection{Sums of distinct weights}

\begin{proof}[Proof of Theorem~\ref{thm:main}]

The first integral gives
\eqref{eq:measure} by Lemma~\ref{lem:prob}. For $f=\sum_\alpha
Q_\alpha$ the weights at time $n$ are $\alpha B^n$. At fixed
$z$ and fixed $t$ moduli, changing the $t$ angles by $B^n$
preserves Haar measure and brings the exponents back to $\alpha$.
Consequently for every $1\le p<\infty$,
\begin{equation}\label{eq:max}
 \left\|\log|f_n|-\max_\alpha\log|\sigma^n Q_\alpha|\right\|_{L^p(\mu)}
 \ll_{f,p} 1 .
\end{equation}
This holds at all radii. Indeed, divide by the largest term in
modulus and use the fixed-support estimate in Lemma~\ref{lem:prob}.
It holds also when one coefficient vanishes, outside the null set
where all vanish.

By Proposition~\ref{prop:normal}, if $k=k(f)=0$ all terms
are periodic. Otherwise the normalized logarithms
converge to the maximum of the limits for weights of order $k$,
including zero in the maximum if lower orders occur. The Newton
polytopes are convex hulls of the individual polytopes since the
supports are disjoint. Their limit gives a common leading coefficient
of the degree by the support formula in Proposition~\ref{prop:degree}.
It is positive by that proposition. The limit of $m(f_n)/|n|^k$
exists, and Lemma~\ref{lem:two} and Proposition~\ref{prop:degree}
show that it too is positive.

It remains to check that the limiting polytope has positive
diameter. Suppose it is $\{v\}$. For each infinite-orbit boundary
prime $P$, boundedness of $\ord_P f_n$ gives
$\langle v,-v_P\rangle\ge0$. With $h$ and $T=T_F^h$ as in
Lemma~\ref{lem:two}, the identity
$h_{f_{n+h}}=h_{f_n}\circ T$ also gives
$\langle v,T(-v_P)\rangle\ge0$. These directions positively span
$V$, so $v$ vanishes on $V$. This contradicts
$d_V(f_n)\gg |n|^k$.

For the map use the list of coordinates with $1$ adjoined.
The weights of the $x_i$ span the row space. Hence their
largest index is $b-1$, also under our convention when $r=0$.
Taking the convex hull for degrees and the maximum for measures
proves the last assertion.
\end{proof}

\subsection{Leading coefficients and gradings}

We work under the assumptions on $F$ in Theorem~\ref{thm:main}.
Let $\mathcal U=\bigcap_{n\in\Z}\sigma^n L$ be the ring of
Laurent orbits, including zero. By the proof of
Proposition~\ref{prop:degree} it contains every homogeneous
component of each of its elements.
For even $l\ge0$ write $\mathcal U_l$ for the elements
of exponent at most $l$, including zero. These are subrings
since they consist of sums of terms whose weights satisfy
$\alpha N^{l+1}=0$.

\begin{proposition}\label{prop:grading}
\begin{enumerate}
\item For homogeneous $Q\in\mathcal U$ with $k(Q)>0$, the
limiting logarithm
of Theorem~\ref{thm:main}\textup{(3)}, its mean at each
radius and the support function of the limiting Newton
polytope are linear in $\eta(Q)$. In particular all
positive even exponents use a single real linear functional
$\lambda$ for the leading Mahler coefficient
$\gamma_Q=\lambda(\eta(Q))$.
\item For every positive even $l$ the rule
$\alpha\mapsto\lambda(\alpha N^{l-1}/l!)$ gives a
nonnegative $\sigma$-invariant grading of $\mathcal U_l$ with degree-zero
part $\mathcal U_{l-2}$. We can choose one rational
linear functional in place of $\lambda$ to give integral
gradings with the same degree-zero parts.
\item For every even $l\ge0$ the projection
$\mathcal U\to\mathcal U_l$ that discards the terms
of higher exponent is a ring retraction commuting with
$\sigma$. For nonzero $f,h\in\mathcal U$,
$k(fh)=\max\{k(f),k(h)\}$.
\end{enumerate}
\end{proposition}
\begin{proof}

Uniqueness in \eqref{eq:homlimit} makes $H_\eta$ linear
on the span of the vectors $\eta(Q)$. Thus every linear
relation among these vectors holds for the limiting logarithms
almost everywhere. By continuity in the radii it holds in
angular $L^p$ at every radius. Integration gives the assertion
for the means, and \eqref{eq:slope} gives it for the support
functions.

Take $l>0$ even. On weights of exponent $l$ the proposed
degree is positive by Theorem~\ref{thm:main}. On the
remaining weights in $\mathcal U_l$ we have
$\alpha N^{l-1}=0$. Shifting time by one preserves
the leading coefficient, so the grading is invariant.

For the integral version use instead the sum of the
widths of the limiting polytope in the coordinate
directions. This too is linear in $\eta$ and is positive by
Theorem~\ref{thm:main}(3). It is rational by the polynomial
formulas at integral weights in the proof of
Proposition~\ref{prop:degree}. Extend the functional from
the rational span to $\Q^r$ and clear denominators,
including the finitely many relevant factorials.

Projection to degree zero in a nonnegatively graded ring
is multiplicative. Composing the projections down to
$\mathcal U_l$ gives the assertion, since $\alpha B$
and $\alpha$ have the same index. The product formula
also follows from additivity of Mahler measure and
positivity of each leading coefficient.
\end{proof}

In particular the periodic elements form a retract
$\mathcal U_0$ of $\mathcal U$. The same projections
restrict to every subring closed under taking homogeneous
components.

\step{Mutation loops}

A \emph{mutation loop} is a sequence of mutations returning to
the seed up to a permutation and compatible signs, preserving
the mutation pattern in both directions.

\begin{corollary}\label{cor:lp}
Let $F$ come from a mutation loop in a Laurent phenomenon algebra
over $\Z$ with all variables mutable. Suppose that the exchange
polynomials of one seed are homogeneous under a scaling torus
for which \eqref{eq:skew} holds, with $B$ unipotent and
$\kappa(Z)\ge0$. Then Theorem~\ref{thm:main} holds in every
cluster. For each nonperiodic cluster variable the exponent
is independent of the cluster in which we compute the degree
and the measure. In Theorem~\ref{thm:fraction}(1) we may take
$q=1$.
\end{corollary}

\begin{proof}
The \emph{upper algebra}, the intersection of the Laurent rings
of all clusters, satisfies \eqref{eq:ring} in every cluster
by \cite[Corollary~4.3 and its proof]{Gap}. Each mutation
reverses the sign of logarithmic volume. Homogeneity propagates
by the mutation rule \cite[\S2]{LP}. The normalized
exchange differs from a homogeneous polynomial by a monomial.
Assign the new variable the weight of the normalized exchange
minus that of the old variable. Specializing another variable to
zero, making the prescribed substitution and removing common
factors all preserve homogeneity. Indeed every factor of a
homogeneous polynomial is homogeneous, since the convex
hulls of the weights add under multiplication.

The new variables thus carry the same torus action. Their
weights still generate the character lattice, since a mutation
changes the list by an invertible integral operation. The
automorphism of the scaling torus is unchanged, as are the
quotient function field and its periodic subfield. By
Theorem~\ref{thm:criterion} we can apply
Theorem~\ref{thm:main} in the new cluster, using the Laurent
phenomenon \cite[Theorem~5.1]{LP}.

For the last assertion, the upper algebra equals the intersection
of the Laurent rings of one cluster and its immediate neighbors
\cite[Theorem~1.3]{Star}. It is therefore factorial
\cite[Theorem~5.19]{Pom}. Each cluster variable is prime
there. Indeed it is an irreducible exchange polynomial times
a unit in its own neighboring ring, and a unit in the other
rings of the intersection. Thus divisibility in that neighbor
implies divisibility in the intersection. The variables of a
cluster are pairwise nonassociate by the same argument.
Factoriality makes the divisor class group trivial, so $q=1$
in the construction of Section~\ref{sec:height}.
\end{proof}

The upper algebra is closed under taking homogeneous
components, since it is an intersection of graded Laurent
rings. Thus the projections in Proposition~\ref{prop:grading}
restrict to this algebra.

\section{Zeros in a birational chart}\label{sec:chart}

A birational substitution can introduce large powers of a
fixed polynomial. We show that even after these factors are
removed, the remaining zeros of a Laurent orbit account for
its full order of growth. This is the positivity argument
common to Theorems~\ref{thm:chart} and~\ref{thm:fraction}.

For a dense open $V$ of the $y$ torus over $\Q$ and a
nonzero rational function $P$ in $y$, let $R_V(P)$ be the
product of the primitive integral equations of the prime
divisors of zeros of $P$ on $V$, with their multiplicities.
We use the equations of their closures in affine space, so
$R_V(P)$ has no variable factors and is defined up to sign.

\begin{proposition}\label{prop:strict}
Let $F$ be as in Theorem~\ref{thm:main}. Fix a Laurent orbit
of $f$ of exponent $k>0$ and a chart $x=H(y)$.
On any dense open $V$ over $\Q$ on which $H$ is an
isomorphism onto an open of $X$, the product
$R_n=R_V(f_n\circ H)$ satisfies
\begin{equation}\label{eq:strict}
 m(R_n)\asymp\deg R_n\asymp |n|^k .
\end{equation}
\end{proposition}

The main difficulty is the lower bound for $m(R_n)$. If it
fails, we will obtain a support function from the limiting
logarithm of one homogeneous component.

\subsection{When a limiting logarithm is a support function}

The support function of a compact convex set with more than
one point cannot be differentiable at the origin. Indeed in a
direction of positive width its two one-sided derivatives
differ by that width. In log radii the origin corresponds to
the unit torus. Thus it suffices to prove smoothness near
one general point of this torus. A representation by a support
function will force part of the logarithm to descend to the
field of periodic functions. We can then recover that part by
integration on the fibers.

\begin{lemma}\label{lem:rigid}
Let $F$ be as in Theorem~\ref{thm:main} and let $\Phi$ be the
limiting logarithm of a homogeneous Laurent orbit of positive
exponent. Suppose that in a chart $x=H(y)$ we have, almost everywhere
with respect to complex volume,
\begin{equation}\label{eq:chartform}
 \Phi(H(y))=h_{L_*}(\Log y)+a+\sum_{i=1}^h b_i\log|J_i(y)| ,
\end{equation}
where $h_{L_*}$ is the support function of a nonempty compact
convex set $L_*\subset\R^d$, $a,b_i\in\R$ and $J_i$ are
nonzero rational functions over $\Q$. Then $L_*$ is a point.
\end{lemma}
\begin{proof}
\step{Reduction to finitely many periodic functions}
Let $Q=t^\alpha p(z)$ give the limit $\Phi$ at exponent $k$.
By \eqref{eq:homlimit} we have $\Phi(t,z)=\beta\Log t+\psi(z)$
with $\beta=\alpha N^k/k!$ and $\beta N=0$.
Write $u=(y_1,\ldots,y_d,J_1,\ldots,J_h)\circ H^{-1}$.
For a real row $c$ set $\ell_c=c\Log u$. Then
\eqref{eq:chartform} becomes
\[ \Phi=a+\sup_{c\in\mathcal C}\ell_c,\qquad \mathcal C=L_*\times\{(b_1,\ldots,b_h)\} . \]
We enclose $\mathcal C$ in a rational polytope whose
vertices give periodic functions of the same weight.

Shifting the orbit by one gives $\Phi\circ F=\Phi$ almost
everywhere. Moreover $\Phi$ is locally essentially bounded above.
Indeed on each compact subset of the complex torus, for $|n|\ge1$,
\[ \log|Q_n(x)|\le\log\|Q_n\|_1+h_{Q_n}(\Log x)\le C |n|^k \]
by \eqref{eq:jensen} and Theorem~\ref{thm:main}.
Thus $\ell_c\circ F^n\le\Phi-a$ almost everywhere for each
$c\in\mathcal C$ and $n\in\Z$. For every prime divisor $P$
of the torus over $\Q$ we obtain
\[ \sum_i c_i\ord_P(\sigma^n u_i)\ge0 . \]
Otherwise $\ell_c\circ F^n$ would tend to $+\infty$ near
a general smooth point of $P$, contradicting the upper bound
on a set of positive volume. There are only finitely
many distinct inequalities, since
$\ord_P(\sigma^n u_i)=\ord_{\sigma^{-n}P}u_i$ on $A$ and
the divisors $\divi_A u_i$ have finite support.

In the $(t,z)$ coordinates let $e_j$ denote the direction
of $t_j$. Letting $|t_j|$ tend to infinity and to zero in
$\ell_c\le\Phi-a$ gives two further inequalities
\[ \sum_i c_i h_{u_i}(\pm e_j)\le\pm\beta_j . \]
Indeed by Fubini we may fix generic values of the other
variables and compare the leading powers in $t_j$.

Intersect these half-spaces with a large integral box
containing $\mathcal C$. The vertices $v_0,\ldots,v_s$ of the
resulting polytope are rational. Choose a positive integer
$D$ with every $Dv_i$ integral and let $G_i=u^{Dv_i}$.
The order inequalities make all $\sigma^nG_i$ Laurent over
$\Q$. The two support inequalities force every monomial of
$G_i$ to have $t$-weight $D\beta$. Indeed they bound its
$j$th exponent both above and below by $D\beta_j$. Thus
$G_i=t^{D\beta}r_i(z)$.

By Section~\ref{sec:degree} a fixed integer clears all
coefficient denominators of these iterates. Since $\beta N=0$,
Theorem~\ref{thm:main}(1) gives periodicity of each $G_i$.

\step{Descent}
Every ratio $r_i/r_0=G_i/G_0$ lies in $K^\times$.
Let $\pi$ be the rational map from $Y$ to a model of $K$.
For $c\in\mathcal C$, writing $c$ as a convex combination
of the vertices expresses $\ell_c-\ell_{v_0}$ as the corresponding
combination of $D^{-1}\log|r_i/r_0|$. Taking the supremum
over a countable dense subset of $\mathcal C$, we see that
$\psi-D^{-1}\log|r_0|$ is measurable with respect to $\pi$.

\step{Averaging on the fibers}
Choose $q>0$ with $g^q$ fixing $K$ and write
$F^q=(t^{B^q}R_q(z),g^q(z))$. Use the probability $\nu$ of
Lemma~\ref{lem:prob} and let $\Pi_q$ project onto the
$g^q$-invariant functions in $L^2(\nu)$. Apply
\eqref{eq:homlimit} to this return with
$\eta_q=\alpha(B^q-I)^{k-1}/k!$. The limit for the return
is $q^k\Phi$, and $\eta_q(B^q-I)=q^k\beta$. Hence
\[ q^k\psi=H^{(q)}_{\eta_q}+\Pi_q(\eta_q\Log R_q),\qquad \Pi_q H^{(q)}_{\eta_q}=0 . \]
The $\pi$-measurable subspace of $L^2(\nu)$ lies in the range
of $\Pi_q$, since $g^q$ fixes the base. Conditional expectation
given $\pi$ therefore annihilates the first term and removes
$\Pi_q$ from the second. Since $\psi-D^{-1}\log|r_0|$ is $\pi$-measurable,
\[ \psi-D^{-1}\log|r_0|=\mathbb E_\nu\!\left[q^{-k}\eta_q\Log R_q-D^{-1}\log|r_0|\ \middle|\ \pi\right] . \]

Apply Lemma~\ref{lem:fibermean} to $r_0$ and the components of
$R_q$. On the intersection of the resulting open sets this
conditional mean has a smooth representative. Pulling back
and omitting the zeros and poles of $r_0$ gives a smooth
representative of $\Phi=\beta\Log t+\psi$ on a nonempty
Zariski open of $X$. In the new chart choose a point
of the unit torus in this open set, avoiding also the fixed
divisors and the exceptional sets. This is possible by
Zariski density. Both sides of \eqref{eq:chartform} are
continuous nearby, so they agree everywhere there. Varying
the moduli at fixed angles shows that $h_{L_*}$ is differentiable
at zero. By positive homogeneity it is linear, so $L_*$
is a point.
\end{proof}

\begin{lemma}\label{lem:fibermean}
Under the hypotheses of Theorem~\ref{thm:main}, let $\pi$ be
the rational map from $Y$ to a smooth model of $K$, and let
$\nu$ be the probability constructed in
Lemma~\ref{lem:prob}. For any $r\in\Q(Y)^\times$ the
conditional mean $\mathbb E_\nu[\log|r|\mid\pi]$ is represented
by a smooth function on a nonempty Zariski open of the base.
\end{lemma}
\begin{proof}
Resolve the zero and pole divisors of $r$ on the smooth
generic fiber \cite[Theorem~1.0.1]{W}. Spread out
the resulting model and shrink the base so that the family
is smooth and proper and the support of these divisors has
relative simple normal crossings. The relative form $\omega$
from the proof of Theorem~\ref{thm:criterion} is regular on
the generic fiber, hence also on this family after further
shrinking.

On a common open write $\Omega=\pi^*\theta\wedge\omega$ for
the chosen top form $\theta$ on the base. Since $J\in K$,
the factor $(1+|J|)^{-\delta/2}|\theta|^2$ in $\nu$ depends
only on the base. Thus the conditional mean is the integral of
$\log|r|$ against $|\omega|^2$ on the fiber divided by the
mass of $|\omega|^2$. Passing to the proper model changes only
null sets. In local fiber coordinates $\zeta$ the logarithm
is a smooth function plus a sum of multiples of $\log|\zeta_i|$.
A smooth partition of unity over a neighborhood of each base
point allows differentiation under the integral in every base
direction, since the singular terms are locally integrable
and independent of the base coordinates. The normalizing mass
is smooth and positive after shrinking the base.
\end{proof}

\subsection{Extracting one homogeneous component}

\begin{proof}[Proof of Proposition~\ref{prop:strict}]
Write $M_n=|n|^k$. Factor
\[ f_n\circ H=U_nR_n,\qquad U_n=a_n\prod_{i=1}^h J_i^{b_{i,n}}, \]
where the $J_i$ are the variables and primitive integral equations
of the omitted divisors, $b_{i,n}\in\Z$ and $a_n\in\Q^\times$.
The degree bound gives $|b_{i,n}|+\deg R_n=O(M_n)$.
Also $|\log|a_n||+m(R_n)=O(M_n)$. Indeed Theorem~\ref{thm:main}
and \eqref{eq:jensen} give $\log\|f_n\|_1=O(M_n)$. Substitution
of $H$ and clearing denominators produce two integral polynomials
with the same bound by submultiplicativity. Their contents
control the scalar, and their measures bound those of their
integral factors.

\step{Extraction}
Choose a homogeneous term $Q$ of $f$ with $k(Q)=k$.
There is a fixed nonzero integral polynomial $E$ such that
$S_n=E(Q_n\circ H)/U_n$ is integral Laurent and
\begin{equation}\label{eq:extract}
 D(S_n)\ll 1+\deg R_n,\qquad
 \log\|S_n\|_1\le\log\|R_n\|_1+O(\log M_n).
\end{equation}
Indeed let $\partial$ be the column of Euler derivations
$t_i\partial/\partial t_i$. On the iterate of a term of weight
$\alpha$, the commuting operators $(B^{-n})^{\mathsf T}\partial$
have joint eigenvalue $\alpha^{\mathsf T}$. A fixed product of
integral linear polynomials in these operators kills all other
terms and multiplies $Q_n$ by a fixed nonzero integer.

Transport the derivations to the $y$ chart. Conjugating a
transported derivation $V'$ by $U_n$ adds multiplication by
$\sum_i b_{i,n}V'(J_i)/J_i$. After conjugation the product
acts on $R_n$ as a differential operator of fixed order $m$.
Its coefficients are polynomials in the entries of $B^{-n}$
and the $b_{i,n}$ with fixed rational functions of $y$ as
coefficients. One $E$ thus clears all denominators, including
the fixed integer multiplier. Since the parameters grow at
most polynomially and
$\|\partial_y^\rho R_n\|_1\le(1+\deg R_n)^m\|R_n\|_1$
for $|\rho|\le m$, we obtain \eqref{eq:extract}.

\step{Diameter}
On $V$ away from $E=0$, the zeros of $S_n$ and $Q_n\circ H$
agree with multiplicities. Remove a monomial from $S_n$ to
obtain a polynomial of degree $O(\operatorname{diam}\Newt(S_n))$.
After composition with $H^{-1}$ the reduced numerator is
divisible, with multiplicities, by every nonmonomial prime
factor of $Q_n$ meeting the image of this open. Its degree
is still $O(\operatorname{diam}\Newt(S_n))$. The finitely many
omitted primes have bounded multiplicities by $\divi_A Q$.
Since monomials do not affect diameter,
Theorem~\ref{thm:main}(3) and \eqref{eq:extract} give
\[ M_n\ll\operatorname{diam}\Newt(Q_n)\ll 1+\operatorname{diam}\Newt(S_n)\ll 1+\deg R_n . \]

\step{Mahler measure}
Suppose $m(R_n)=o(M_n)$ along a subsequence. The multiplicities
of its factors are bounded by the orders in $\divi_A f$ since
$H$ is an isomorphism on $V$. The sum of the coordinate
widths of $R_n$ is at most $d\deg R_n=O(M_n)$. Thus
\cite[Lemma~2.5]{Entropy} gives $\log\|R_n\|_1=o(M_n)$ and
\eqref{eq:extract} gives $\log\|S_n\|_1=o(M_n)$. Pass to a further subsequence with
\[ M_n^{-1}\Newt(S_n)\to L_*,\qquad M_n^{-1}\log|a_n|\to a,\qquad M_n^{-1}b_{i,n}\to b_i . \]
The limit $L_*$ has positive diameter. At every radius the
angular $L^1$ distance between $\log|S_n|$ and
$h_{S_n}(\Log y)$ is at most $2\log\|S_n\|_1$, since their
difference has nonnegative mean and is bounded above by
$\log\|S_n\|_1$. Divide the logarithm of
$Q_n\circ H=U_nS_n/E$ by $M_n$ and pass to the limit in
measure. We obtain \eqref{eq:chartform} for $\Phi_Q$,
contradicting Lemma~\ref{lem:rigid}.
\end{proof}

\section{Projective height and Laurent times}\label{sec:height}

We prove Theorem~\ref{thm:fraction} and deduce
Theorem~\ref{thm:chart}. The first problem is to represent
a projective map by Laurent orbits that stay coprime. The
second is to compute the common factors introduced by a
change of chart. A divisor calculation solves the first
problem. For the second we use complex logarithms for
polynomial factors and local valuations for integer content.

For part~(1) of Theorem~\ref{thm:fraction} we allow $B$ to be
quasi-unipotent. We keep the other hypotheses of
Theorem~\ref{thm:main}. The first integral remains invariant
on taking a power.

\subsection{A lift by divisor classes}

We use a multisection ring, as in the construction of
total coordinate rings \cite{EKW}. Write $\mathrm{Cl}(A)$
for the group of divisors of $A$ modulo principal divisors.
The boundary primes generate it. Indeed, after localization
the divisor of any class representative is principal since
$L$ is factorial. Subtracting this principal divisor on $A$
leaves only boundary primes. The relations are generated by
the divisors of the $x_i$, since the units of $L$ are the
signed monomials. In particular $\mathrm{Cl}(A)$ is finitely
generated.

\begin{proposition}\label{prop:lift}
The action $T_A$ is quasi-unipotent. There is an extension of
$\sigma$ to
$\Q(X)(\zeta_1,\ldots,\zeta_h)$, where $h=\operatorname{rank}\mathrm{Cl}(A)$,
satisfying \eqref{eq:ring} and \eqref{eq:skew} with scaling
variables $(t,\zeta)$ over the original $z$. Its scaling matrix
$W$ is quasi-unipotent. There is a fixed integer $r_0>0$
such that for every reduced tuple $[p_0:\cdots:p_m]$ we can
represent $[p_0^{r_0}:\cdots:p_m^{r_0}]$ by Laurent orbits
$G_i$ of the same $\zeta$-weight whose iterates have no common
nonunit factor in $L[\zeta^{\pm1}]$ at any time.
\end{proposition}
\begin{proof}
Choose $r_0$ killing the torsion of $\mathrm{Cl}(A)$.
Represent a basis of $r_0\mathrm{Cl}(A)$ by a column of
effective boundary divisors $D_1,\ldots,D_h$, denoted by
$\Delta$. To ensure effectivity add multiples of
$\divi_A(x_1\cdots x_d)$. Let
\[ \widetilde A=\bigoplus_{\alpha\in\Z^h} \{a\in\Q(X):\divi_A a+\alpha\Delta\ge0\}\zeta^\alpha , \]
where we include zero in each summand. The \emph{defining divisor}
of a nonzero term $a\zeta^\alpha$ is $\divi_A a+\alpha\Delta$.
This ring contains $\Z[x,\zeta]$ by effectivity and lies in
$L[\zeta^{\pm1}]$ by the condition away from the boundary. A unit must be
a single term with $\divi_A a+\alpha\Delta=0$. Independence
of the classes gives $\alpha=0$ and $a=\pm1$.
The ring is Krull. It is the intersection of $\Q(X)[\zeta^{\pm1}]$
and the valuation rings of the Gauss extensions of the
prime orders of $A$, with values on the $\zeta_i$ given
by the coefficients of the $D_i$. This family of discrete valuations, including
the Laurent prime orders over $\Q(X)$, has finite character by
finite support on $A$.

The action on the chosen classes gives a unimodular
matrix $J_A$ and a tuple $a=(a_i)_{i=1}^h$ in
$(\Q(X)^\times)^h$ such that $\sigma\Delta=J_A\Delta+\divi_A a$,
where orders are taken componentwise. Define $\widetilde\sigma$ on the original field
by $\sigma$ and set $\widetilde\sigma\zeta=\zeta^{J_A}a$. Then
\[ \divi_A((\sigma u)a^\alpha)+\alpha J_A\Delta =\sigma(\divi_A u+\alpha\Delta) . \]
Since $J_A$ is unimodular, this gives an automorphism of
$\widetilde A$. Its logarithmic Jacobian is the original one
times $\det J_A$.

\step{Growth of the action on classes}
Every boundary prime lies in the divisor of some $x_i$.
If its translate by $\sigma^n$ is off the boundary, it is
represented in $L$ by a prime factor $P\in\Z[x]$ of the
polynomial $x^\gamma\sigma^n x_i$, where $x^\gamma$ is the
smallest monomial denominator. We allow $P$ to be a rational
prime number. Its class on $A$ is the negative of the class
of the boundary part of $\divi_A P$. At each boundary prime
the order of $P$ is between zero and the order of
$x^\gamma\sigma^n x_i$, since the other factors are in $A$.
This last order is $O(1+\deg F^n)$ by boundedness of the
orders in $\sigma^n\divi_A x_i$ and the degree bound on
$x^\gamma$. Translates still on the boundary have only
finitely many possible classes. Expressing the translates of
the $D_i$ in the chosen rational basis gives
$J_A^n=O(1+\deg F^n)$. Theorem~\ref{thm:main} on a unipotent
return and composition with finitely many powers give a
polynomial bound. Thus $J_A$ is quasi-unipotent by Kronecker's
theorem.

\step{Preservation of the quotient}
Every nonboundary prime in the divisor of an $a_i$ belongs to
the translate of a boundary prime. It therefore divides some
$\sigma x_j$ in $L$. This Laurent polynomial is homogeneous in
$t$, and so are its factors by addition of weight polytopes.
Since Laurent units are homogeneous, $a_i=t^{\beta_i}r_i(z)$
for some row $\beta_i$. Thus $W$ is block triangular with
diagonal blocks $B,J_A$. Any $q>0$ making both $B^q$ and
$J_A^q$ unipotent makes $W^q$ unipotent.

\step{Removing common factors}
Write $D_*=-\min_i\divi_A p_i$, with the minimum taken prime by
prime. Its class $c(\Psi)=[D_*]\in C_A$ is independent of the
representative, since a common multiplier changes $D_*$ by a
principal divisor. In particular $c(\Psi\circ F)=T_A c(\Psi)$,
and $c([f:1])$ is the class of the pole divisor of $f$.
Write $r_0 D_*=\alpha\Delta+\divi_A u$. The elements
$G_i=p_i^{r_0}u\zeta^\alpha$ have effective defining divisors
with coefficientwise minimum zero, since their defining divisors
are $r_0(\divi_A p_i+D_*)$. This property persists under
iteration. At any time the $\zeta$-monomial is common to all
entries. Off the boundary the defining orders are exactly the
orders of their Laurent coefficients in $L$, including the
orders at rational primes. This proves the asserted coprimality.
\end{proof}

\subsection{The exponent and the common quasiperiod}
Fix $q>0$ making $W^q$ unipotent. Set $N_*=W^q-I$,
$G_{i,n}=\widetilde\sigma^nG_i$ and let $s_*(\alpha)$ denote
the index of a weight for $N_*$ as in \eqref{eq:order}. Take
\begin{equation}\label{eq:liftorder}
 k=\max_{i,\,\alpha} 2\left\lceil s_*(\alpha)/2\right\rceil ,
\end{equation}
where $\alpha$ runs through the $(t,\zeta)$-weights of $G_i$.
At time $a$ the weights are $\alpha W^a$, with unchanged
indices since $W$ commutes with $N_*$. If $k=0$,
Theorem~\ref{thm:main} applied to the return makes every entry
periodic. Thus all $(p_i/p_0)^{r_0}$ are periodic. Taking a
further power removes any signs and gives periodicity of $\Psi$.

For the reduced tuple $(p_{i,n})$ of $\Psi\circ F^n$,
uniqueness of factorization gives
\[ G_{i,n}=\epsilon_n x^{\beta_n}\zeta^{\delta_n}p_{i,n}^{r_0}\quad\text{for all }i,\qquad \epsilon_n\in\{\pm1\} . \]
Indeed both tuples are coprime in $L[\zeta^{\pm1}]$, so their
common multiplier has order zero at every prime of that ring.
Thus for $\mathcal B=\{\one,-e_1,\ldots,-e_d\}$,
\begin{equation}\label{eq:tupledegree}
 r_0\deg(\Psi\circ F^n)=\sum_{w\in\mathcal B}\max_i h_{G_{i,n}}(w,0).
\end{equation}
The common shift cancels since $\sum_{w\in\mathcal B}w=0$,
and the minimum in each variable of the reduced tuple is zero.
Here $(w,0)$ is a weight in the coordinates $(x,\zeta)$.
Let $G=(h_{g_i})_i$ act on quotient weights as in
Proposition~\ref{prop:degree}. Let $e$ be the least common
multiple of the periods under $G^q$ of the quotient projections
of the finitely many weights $(w,0)$ in \eqref{eq:tupledegree}.
For each $0\le a<q$ apply the polynomial calculation in that
proposition to the entries $G_{i,a}$ under the return.
The maximum over their terms is eventually polynomial on each
tail in each class of $j$ modulo $e$, where $n=qj+a$. Thus $qe$
is a common eventual quasiperiod for all tuples. Only $q$ will
be needed for the leading limits.

For $k>0$ choose $G_i$ of exponent $k$. Since the
$\zeta$-weight is the same for all monomials of $G_{i,n}$,
Theorem~\ref{thm:main}(3) gives, on each progression,
\[ r_0\operatorname{diam}\Newt(p_{i,n})=\operatorname{diam}\Newt(G_{i,n})\gg |n|^k . \]
This bounds the degree from below, and \eqref{eq:tupledegree}
gives the upper bound. Thus $\deg(\Psi\circ F^n)\asymp |n|^k$ and
$\Psi$ cannot be periodic. Composition bounds this exponent
by that of $F$. This also proves independence of the choices
in \eqref{eq:liftorder}.

\subsection{Reduction in a birational chart}\label{sec:reduction}
After clearing the chart denominators, each lifted entry is
a product of three factors. One is an integer common to the
tuple. The second is a product of fixed polynomials supported
outside the open of isomorphism, with varying multiplicities.
The third is the $r_0$th power of the desired reduced entry.
We first recover the polynomial multiplicities from complex
logarithms. In the next subsection we recover the integer by
working at finitely many rational primes.

\begin{lemma}\label{lem:resultant}
Let $M_n\to\infty$ and let $P_n$ be nonzero integral
polynomials of degree $O(M_n)$ such that
$M_n^{-1}\log|P_n|$ converges locally in measure for
complex volume to a finite function almost everywhere.
Then $M_n^{-1}\Newt(P_n)$ converges. For every fixed
irreducible polynomial $J$ over $\Q$, the sequence
$M_n^{-1}\ord_J P_n$ converges as well. Both limits depend
only on the limiting function.
\end{lemma}
\begin{proof}
The first assertion follows from \eqref{eq:slope}. In particular
$\deg_u P_n/M_n$ converges for each variable $u$.

Choose $u$ with $b=\deg_u J>0$ and denote the remaining
variables by $z$. Use a primitive integral representative
of $J$ and form
\[ R_n(s,z)=\operatorname{Res}_u(J(u,z)-s,P_n(u,z)). \]
These are nonzero integral polynomials of degree $O(M_n)$.
Away from the branch locus and the zeros of the leading
coefficient $A(z)$ of $J$, they are products over the $b$
local inverse branches of $(u,z)\mapsto(J(u,z),z)$ times
$A(z)^{\deg_u P_n}$. Each branch is a local biholomorphism.
Change of variables on compact subsets and exhaustion off
the exceptional null set give local convergence in measure
of the normalized logarithms of $R_n$. Their limit is
determined by the given limit for $P_n$.

Write $P_n=J^{v_n}P'_n$ with $J\nmid P'_n$. Over $\Q(z)$
the polynomial $J$ is irreducible by Gauss's lemma. Hence
$\operatorname{Res}_u(J,P'_n)\ne0$, while
$\operatorname{Res}_u(J-s,J)=A(z)^b s^b$. By multiplicativity
the least $s$-exponent of $R_n$ is exactly $b v_n$.
Applying the first assertion to $R_n$ proves the second.
\end{proof}

Fix a progression $n=qj+a$ and abbreviate $M=|j|^k$, with
$k>0$. We suppress $j$ in the notation for the entries and
their common factors. Extend the chart by
$\widetilde H(y,\zeta)=(H(y),\zeta)$.
Write $H_i$ as a quotient of integral polynomials. For $A_*$
take a sufficiently high fixed power of the product of all
their numerators and denominators and the variables $\zeta_i$.
The exponents of every $G_{i,n}$ are $O(M)$ by
Proposition~\ref{prop:degree} applied to the return.
Thus the same $A_*$ works for every residue, and
\[ P_i=A_*^{M}(G_{i,n}\circ\widetilde H)\in\Z[y,\zeta] \qquad (|j|\text{ sufficiently large}) . \]
These polynomials have degrees $O(M)$. Their logarithms divided by
$M$ converge locally in measure, with the same limits for
both signs, by Theorem~\ref{thm:main} and change of variables.
An entry of smaller exponent contributes zero before clearing.

Over $\Q$ every common prime divisor of the $P_i$ lies
outside a fixed open set. Indeed on the common torus open
where $\widetilde H$ is an isomorphism and $A_*$ is nonzero,
coprimality follows from Proposition~\ref{prop:lift}. Thus only
finitely many irreducible polynomials can occur. Choose their
primitive integral equations $J_1,\ldots,J_s$ and write
$d_\lambda=\min_i\ord_{J_\lambda}P_i$. Let $c$ be
the positive greatest common divisor of the integer contents
of all the $P_i$. If $(p'_i)$ is the reduced tuple for
$\Psi_{j,a}$, we have, up to a common sign,
\begin{equation}\label{eq:reduction}
 P_i=c\left(\prod_{\lambda=1}^s J_\lambda^{d_\lambda}\right)(p'_i)^{r_0} .
\end{equation}
Indeed the ratios agree and the powers of the reduced entries
remain coprime over $\Z[y,\zeta]$. This also removes every common
power of a variable, including the auxiliary variables.

Lemma~\ref{lem:resultant} gives limits for the scaled Newton
polytopes of $P_i$ and for each $d_\lambda/M$.
Subtract the corresponding support functions in
\eqref{eq:reduction} and divide by $r_0$. This gives convergence
for the reduced polytopes and hence for the scaled maximum
total degree. Its limit is positive by comparison under $H$
and $H^{-1}$.

\step{An entry of maximal growth}
Choose any index $i$ of maximal lifted exponent $k$. For
each residue $a$ and chart $H$, let $V$ be any dense open of
the chart torus over $\Q$. Shrink $V$ to a dense open $V^\circ$
on which $H$ is an isomorphism onto its image and all
numerators and denominators used in $A_*$ are nonzero.
Apply \eqref{eq:strict} of Proposition~\ref{prop:strict} to
$G_{i,a}$ under the return on $V^\circ\times\Gm^h$. By \eqref{eq:reduction}
the zero divisor of the iterate there has primitive equation
$R_{V^\circ}(p'_i)^{r_0}$ up to sign. Indeed $A_*$ is a
unit there, no prime divisor is common to the entries, and
adjoining the independent $\zeta$ variables preserves prime
factors in $y$. Thus
\[ \deg R_V(p'_i)\gg M,\qquad \mathcal H_y(\Psi_{j,a})\ge m(p'_i)\ge m(R_V(p'_i))\gg M . \]
Here we used Gauss's lemma and nonnegativity of the measure
of integral factors. The degree bound gives positive limiting
diameter for the reduced entry, since every coordinate
minimum of $R_V(p'_i)$ is zero and widths add.

\subsection{Integer content}
Let $\nu_\ell$ be the valuation at a rational prime $\ell$
with $\nu_\ell(\ell)=1$. The \emph{Gauss order} $\nu_G$
of a polynomial is the minimum $\nu_\ell$ of its coefficients.
Gauss's lemma extends this order to fractions by subtraction.
Outside a fixed finite set of primes the chart and its inverse
reduce to inverse birational maps. At such a prime a polynomial
divided by the $\ell$-part of its content remains nonzero on
reduction and subsequent substitution. Thus the chart
preserves $\nu_G$.

For the fixed tuple only finitely many primes divide the
content of any $P_i$ as $j$ varies. Besides the primes
of bad reduction and those dividing the content of $A_*$,
we need only the finite list from Section~\ref{sec:degree}
applied to the $G_i$ on $\widetilde A$. For the exceptional
primes we use the following local analogue of
\eqref{eq:homlimit}, proved in Appendix~\ref{app:local}.

\begin{lemma}\label{lem:local}
Under the assumptions on $F$ in Theorem~\ref{thm:main}, let $f$ have a
Laurent orbit of exponent $k>0$. For every prime $\ell$ and
chart $H$, the sequence $|n|^{-k}\nu_G(f_n\circ H)$ has a
common limit for both signs of $n$.

Over each finite unramified extension of $\Q_\ell$,
$|n|^{-k}\log|f_n|$ converges locally in measure for Haar
measure. For homogeneous orbits the limits are linear in
\eqref{eq:leadweight}. For a sum of distinct weights they
are the maxima of the term limits at this scale.
For a fixed chart the family of local limits over these
extensions determines the limiting normalized Gauss order.
\end{lemma}

Write $c_i$ for the
positive content of $p'_i$. The $J_\lambda$ are primitive
and the reduced entries have no common integer factor. Thus
\[ \nu_\ell(c)=\min_i\nu_G(P_i),\qquad r_0\nu_\ell(c_i)=\nu_G(P_i)-\nu_\ell(c) . \]
Each $\nu_G(P_i)/M$ converges, since it equals
$\nu_G(A_*)+\nu_G(G_{i,n}\circ\widetilde H)/M$.
Here we apply Lemma~\ref{lem:local} to $G_{i,a}$ under the
return. Smaller exponents, including periodicity, contribute
zero. Summing over the exceptional primes with weights
$\log\ell$ gives convergence of both $(\log c)/M$ and
$(\log c_i)/M$.

Subtracting the logarithms of the common factors in
\eqref{eq:reduction} and dividing by $r_0 M$ gives convergence
in measure of $M^{-1}\log|p'_i|$. The entries
are independent of $\zeta$, so convergence holds in the $y$
variables alone by integration over a fixed annulus in $\zeta$.
The compactness argument in Section~\ref{sec:mahler} gives
angular convergence at every radius. Integration gives the
limits of the individual measures, and integrating the maximum
gives the height limit. This completes part~(1) of
Theorem~\ref{thm:fraction}.

\subsection{Signed logarithms and residue classes}

Fix a nonperiodic tuple of exponent $k>0$. We give a common
argument for the signed logarithm in Theorem~\ref{thm:fraction}
and the projective limits in Theorem~\ref{thm:abelian}.
For each homogeneous term $P$ of
any lifted entry, let $\alpha_P$ be its weight and $\Lambda_a(P)$
the limit of $|j|^{-k}\log|\widetilde\sigma^{qj+a}P|$.
We may work over $\C$ or over any one of the fields in
Lemma~\ref{lem:local}. In either case use the same return and
the same invariant probability for every residue $a$.
Proposition~\ref{prop:grading} and Lemma~\ref{lem:local}
give a linear map $\mathcal L$ on the span of the indicated
vectors such that
\[ \Lambda_a(P)=\mathcal L(\alpha_P W^a N_*^{k-1}/k!) . \]
Terms of smaller exponent have vector zero. This identity
holds for every $a\ge0$, and $\Lambda_{a+q}(P)=\Lambda_a(P)$
by shifting $j$ by one.

\begin{lemma}\label{lem:residues}
Let $\beta=\sum_P c_P\alpha_P$ be a real linear combination
of the lifted weights and let $\ell>0$ be an integer. If
$\beta N_*^{k-1}(W^\ell-I)^{b_0}=0$ for some $b_0>0$, then
$\sum_P c_P\Lambda_a(P)$ has period $\ell$ in $a$.
\end{lemma}
\begin{proof}
Since $W$ commutes with $N_*$, the sum is
$\mathcal L(\beta N_*^{k-1}W^a/k!)$. Its $b_0$th difference
with step $\ell$ vanishes. On each progression of step $\ell$
the sum is therefore polynomial and, by $q$-periodicity, constant.
\end{proof}

If the hypothesis holds for every term separately, the
limits in Theorem~\ref{thm:fraction}(1) have period $\ell$
after normalization by $|n|^k$. Indeed the maxima giving the
logarithms of the lifted entries agree at $a$ and $a+\ell$,
both over $\C$ and over every local extension in
Lemma~\ref{lem:local}. The same clearing polynomial $A_*$
works for all residues. Lemmas~\ref{lem:resultant} and~\ref{lem:local}
therefore give identical limiting multiplicities and contents
in \eqref{eq:reduction}. This proves the assertion for the
reduced entries, since division by $q^k$ changes the scale
from $|j|^k$ to $|qj+a|^k$.

\step{Which Jordan blocks contribute}
Assume henceforth that $B$ is unipotent. Set $N_A=T_A^q-I$,
and let $C_1$ be the generalized $1$-eigenspace of $T_A$.
Projection to the $\zeta$-weight followed by
$\alpha\mapsto[\alpha\Delta]$ intertwines $W$ with $T_A$.
It sends every weight of the lift of $\Psi$ to $r_0 c(\Psi)$.
Hence if
\begin{equation}\label{eq:stepclass}
 (T_A^\ell-I)^{b_0}N_A^{k-1}c(\Psi)=0
 \qquad\text{for some } b_0>0 ,
\end{equation}
then $\beta N_*^{k-1}(W^\ell-I)^{b_0}$ lies in the kernel of
the projection for every such weight $\beta$. There $W$ acts
by $B$, so a further power of $W^\ell-I$ kills this row.
Lemma~\ref{lem:residues} gives step $\ell$.

On a Jordan block of size $s$, $N_A$ has nilpotency index $s$,
since the eigenvalues of $T_A$ are simple roots of $X^q-1$.
Thus only blocks of size at least $k$ survive in
$N_A^{k-1}C_A$, and \eqref{eq:stepclass} holds with $\ell=\rho_k$.
As $\rho_k\mid\rho_2\mid q$, we can merge the residue classes.
For $n=\rho_k j+a$ the limits normalized by $|j|^k$ are the
ones normalized by $|n|^k$ multiplied by $\rho_k^k$. This proves
both bounds in Theorem~\ref{thm:fraction}(3). Step one suffices whenever
$N_A^{k-1}c(\Psi)\in C_1$, in particular for periodic classes.

\begin{proof}[The signed limit in Theorem~\ref{thm:fraction}]
Lift the pair $[f:1]$ in the original chart. All terms in the two entries
have the same $\zeta$-weight. Each difference of their weights
therefore lies in the subspace on which $W$ acts by $B$.
By Lemma~\ref{lem:residues} with $\ell=1$, changing $a$ adds
the same function to every limiting term logarithm. It cancels in the
difference of the two maxima in \eqref{eq:max}. The ratio of
the lifted entries is $f_{qj+a}^{r_0}$. Dividing the difference
by $r_0q^k$ gives the full limit of $|n|^{-k}\log|f_n|$.
The convergence criterion in Section~\ref{sec:mahler}
extends this limit to every chart.
Inverting a function with positive leading coefficient
gives a negative coefficient.
\end{proof}

\step{Functions on the quotient}
We prove the last assertion of Theorem~\ref{thm:fraction}(2)
in a stronger form. For every fixed $f\in\Q(Y)^\times$, chart $H$ and $1\le p<\infty$, locally
uniformly in $u$,
\begin{equation}\label{eq:logquot}
 \big\|\log|f_n(H(e^u\xi))|\big\|_{L^p(\mu)}
 \ll \log(2+|n|).
\end{equation}
First we claim a uniform exponential moment for these logarithms
with respect to complex volume on a compact annulus of the
$y$ torus. In $(t,z)$ use the product of $\rho_a$ on $t$
and the specific probability constructed in
Lemma~\ref{lem:prob} on $z$. The claim holds for this
probability by invariance of the $z$ marginal and the small
positive and negative moments of a fixed rational
function. The latter follow from the fixed-support bound and
exponential radial decay, using H\"older for the density.

The pushforward by $H$ of logarithmic volume on the annulus
has density in $L^{1+\epsilon}$ relative to this product for
some $\epsilon>0$. Indeed, to integrate the $(1+\epsilon)$th
power, integrate the $\epsilon$th power of the density in
the original $y$ annulus. Up to a constant the density at
$H(y)$ is
\[ |\Jac_{\log} H(y)|^{-2} \exp(a\|\Log t(H(y))\|_1)\,(1+|J(z(H(y)))|)^{\delta/2} , \]
where $\delta$ is as in Lemma~\ref{lem:prob} and the Jacobian
is computed in logarithmic coordinates. Small powers of each
factor are integrable by the fixed-support estimate applied
to finitely many rational functions. H\"older proves the claim.

Take an annulus whose interior contains the compact set of radii
under consideration. In a ball of log radii of radius $\eta$
about $u$, some radius has angular exponential moment $O(\eta^{-d})$
by Fubini. Integrating the resulting exponential tail, truncated
above by one, bounds the angular $L^p$ norm there by
$O_p(1+|\log\eta|)$. The modulus of continuity in the proof
of Lemma~\ref{lem:compact}, applied to the numerator and
denominator, bounds the change back to $u$ by
$O_p((1+\deg(f_n\circ H))\eta^{c_p})$ for some $c_p>0$.
The degree grows at most polynomially by
Theorem~\ref{thm:main}. Taking
$\eta=(2+|n|)^{-A_1}$ for a sufficiently large constant $A_1$
gives \eqref{eq:logquot} and proves Theorem~\ref{thm:fraction}(2).

\subsection{Zeros, poles and Laurent times}

We can remove any fixed list of prime divisors as well as
the integer content, without losing the leading order.
Recall the notation $R_V$ from Section~\ref{sec:chart}.

\begin{corollary}\label{cor:zeros}
In Theorem~\ref{thm:fraction}(1) let $(p'_i)_i$ be the
reduced tuple on a progression. For any dense open $V$ of
the chart torus over $\Q$ the same convergence assertions
for logarithms, measures and Newton polytopes hold for
$R_V(p'_i)$. One index $i$ gives positive leading measure
and positive limiting diameter for every chart, open and residue.

In particular, for a nonperiodic fraction $f$ of exponent
$k$ let $Z_n=R_V(f_n\circ H)$ and $P_n=R_V(1/(f_n\circ H))$.
On each progression $n=qj+a$ there are $c,\delta>0$ such that
\[ \deg(Z_nP_n)\sim c|n|^k,\qquad m(Z_nP_n)\sim\delta|n|^k . \]
\end{corollary}
\begin{proof}
Divide each reduced entry by its content $c_i$ and by
the powers of the primitive equations of the finitely many
prime divisors in $\mathbb A^d\setminus V$. The result is
$R_V(p'_i)$ up to sign. The normalized logarithm of the
content converges by the preceding calculation, and the
normalized multiplicities converge by Lemma~\ref{lem:resultant}.
Subtracting these contributions gives the logarithmic limits,
hence also the measures and polytopes by \eqref{eq:slope}.
The lower bounds were proved in Section~\ref{sec:reduction}
for any such $V$. For a reduced pair the two products are
exactly $Z_n$ and $P_n$, by coprimality. Both degree and
measure add under multiplication of these polynomials.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chart}]
Suppose (1) holds. Restrict the given chart to an open on which $C_H$ is
nonvanishing and $H$ is an isomorphism onto an open $U$ of
$X$. A prime of $A$ over a rational prime $\ell$ has finite
orbit since $\divi_A\ell$ is invariant. At the specified
times $f_n$ has no pole on $U$, so any pole with infinite
orbit must lie on the boundary or correspond to one of the
prime divisors of $X$ omitted from $U$. An infinite orbit
can visit this finite set only finitely often, as in
\cite[\S1.2]{Exp}. Thus (1) implies (2).

Under (2) all pole divisors of $f_n$ are bounded by one
effective divisor. Each prime in its support contains a nonzero
element of $\Z[x]$, since we can clear a monomial denominator
in any nonzero element of the prime. A product $C$ of
suitable powers of these polynomials gives $Cf_n\in A$
for all $n$ by the Krull property. This proves (3), which
implies (1) in the original chart since $A\subseteq L$.

\step{The full sequence}
Now impose the remaining hypotheses. Since $c([f:1])$ is
periodic, \eqref{eq:stepclass} gives the limits in
Theorem~\ref{thm:fraction}(1) with step one in every chart.

\step{Positive measure}
In a chart with the stated Laurent times take $V$ to be the
complement of the zeros of $C_H$. At each such time there are
no poles on $V$, and $Z_n$ divides $C_H(f_n\circ H)$ in
$\Z[y^{\pm1}]$. Thus Corollary~\ref{cor:zeros} gives
\[ m(f_n\circ H)+m(C_H)\ge m(Z_n)\gg |n|^k . \]
Infinitely many such times force the full limit in
Theorem~\ref{thm:fraction}(2) to be positive.
Along these times \eqref{eq:slope} gives a unique limiting
polytope for the cleared iterates. It has positive diameter,
since widths add, $\deg Z_n\gg |n|^k$, and every coordinate
minimum of $Z_n$ is zero.
\end{proof}

\begin{corollary}\label{cor:times}
Under the assumptions on $F$ in Theorem~\ref{thm:main}, suppose a nonzero
rational function $f$ has infinitely many Laurent times in the
original chart. These times form a union
of residue classes modulo some $q>0$. The conclusions of
Theorem~\ref{thm:main} hold along all of them. The exponent
can be computed by \eqref{eq:order} at any Laurent time.
\end{corollary}
\begin{proof}
By the pole argument above some $q>0$ fixes all poles of $f$.
Membership in $L$ means that all poles are on the boundary.
This gives the assertion about residue classes. Apply
Theorem~\ref{thm:main} to $F^q$ and each Laurent iterate $f_a$.
The periodic field is unchanged, and replacing $N$ by $B^q-I$
does not change weight indices, since $B^q-I$ is $N$ times
an invertible polynomial in $N$. This gives the rule for the
exponent and eventual quasipolynomiality on each progression.
Theorem~\ref{thm:chart} in the original chart gives common
limits when $f$ is nonperiodic.
\end{proof}

\subsection{The least common step}\label{sec:least}

How much of the bound $\rho_k$ is needed for a given map?
We show that finitely many functions on $Y$ detect every
change of leading coefficient, even if we allow all charts.
The family can be chosen before the charts are specified.

Keep $B$ unipotent and fix $q$ with $W^q$ unipotent as in
\eqref{eq:liftorder}.
Write $\bar c(\Psi)$ for the image of $c(\Psi)$ in
\[ \bar C_A=C_A/(\ker N_A+C_1) . \]
Here $\ker N_A$ consists of the periodic classes, since a
periodic vector of a unipotent operator is fixed. For each even
$k$ with $2\le k\le 2\lfloor b/2\rfloor$, let $V_k$ be the
rational span of the $\bar c(\Psi)$ for which
$\deg(\Psi\circ F^n)=O(|n|^k)$. These spaces are nested and
$T_A$-invariant.

Fix a chart $H$. For such a $\Psi$ record the $q$ limits,
indexed by $a=n\bmod q$, of one of the following quantities
for $\Psi\circ F^n\circ H$, divided by $|n|^k$.
\begin{enumerate}
\item the degree,
\item the height,
\item the logarithm of the absolute value of any one reduced
entry, as a function of the point on the complex torus.
\end{enumerate}
Write $L_a(\Psi)$ for these limits, zero at smaller growth
orders. In case (3) the differences $L_{a+1}-L_a$ are independent
of the entry. Indeed the degree of any ratio of entries is
$O(|n|^k)$. Its logarithm divided by $|n|^k$ has a full limit
by Theorem~\ref{thm:fraction}(2), trivially zero for a periodic
ratio. A period in case (3)
therefore works for all the limits in Theorem~\ref{thm:fraction}(1),
by taking maxima, integrals and slopes as in \eqref{eq:slope}.

\begin{proposition}\label{prop:least}
Fix one of the three quantities above. The assignment
\[ \bar c(\Psi)\longmapsto (L_{a+1}(\Psi)-L_a(\Psi))_{a\bmod q} \]
defines a linear map $D_{k,H}$ over $\Q$ on $V_k$. For any
nonempty family of charts $\mathcal S$, the least common period
at scale $k$ is the order of $T_A$ on
\[ V_k\big/\bigcap_{H\in\mathcal S}\ker D_{k,H} , \]
with order one on the zero space. For every $\Psi$ of exponent
$k$ there is a fraction $f\in\Q(Y)$ of exponent $k$ such that
the first differences for $f$ are a common positive multiple
of those for $\Psi$ in all three cases and every chart.
At most $\dim\bar C_A$ fractions suffice to determine all the
common periods simultaneously. At a fixed occurring exponent
and for a prescribed $\mathcal S$, one fraction of that
exponent realizes the three least common periods over $\mathcal S$.
\end{proposition}

\begin{proof}
\step{Additivity}
The \emph{Segre product} of two tuples consists of all pairwise
products of entries. The minimum orders add at every prime,
so the classes add and the product of reduced tuples is reduced,
including at integer primes. Degrees and heights add, and so do
logarithms for the corresponding entries. In particular the
growth order stays at most $k$. If a sum of the $\bar c(\Psi)$
with nonnegative integral coefficients is zero, the corresponding
product has class in $\ker N_A+C_1$. Its differences vanish by
\eqref{eq:stepclass} with $\ell=1$ if its exponent is $k$, and
by normalization otherwise. Thus the same relation holds among
the differences.

To allow negative coefficients, take
$S(X)=(1+X+\cdots+X^{q-1})^{h+1}$, where $h=\dim C_A$.
It kills all generalized eigenspaces other than $C_1$ when
evaluated at $T_A$. Hence $S(T_A)\bar c(\Psi)=0$ gives a
nonnegative relation among the classes of $\Psi\circ F^i$
with coefficient one at $i=0$. Clear denominators in any
rational relation and add multiples of these relations to
eliminate all negative coefficients. Subtracting their
relations among the differences proves linearity.

Composition with $F$ shifts the limits by one place, since
$|n+1|^k/|n|^k\to1$. Thus $D_{k,H}$ intertwines $T_A$ with
cyclic shift. A periodic sequence has the same periods as its
first difference. Indeed a shift fixing the differences adds
a constant to the sequence, and summing over a cycle makes
the constant zero. This proves the formula for the least period.

\step{Passing to the quotient}
For a tuple $\Psi$ of exponent $k$ choose a homogeneous term
$P=u\zeta^\alpha$ attaining the maximum in \eqref{eq:liftorder},
where $u=t^\theta p(z)$. Its iterates are Laurent since distinct
weights remain distinct. On each progression their degrees
and Newton diameters have order $|n|^k$ by
Theorem~\ref{thm:main}. The divisor $E=\divi_A u+\alpha\Delta$ has class
$r_0c(\Psi)$. Write $E=E_\infty+E_{\rm per}$ according as the
prime orbits are infinite or finite. Although we do not assume
that $\widetilde A$ is graded in $t$, we have $E_\infty\ge0$.
Indeed $\sigma^nE$ is the defining divisor of
$\widetilde\sigma^nP$ and is effective off the boundary.
Each infinite orbit eventually leaves the finite boundary.

Choose a large multiple $L$ of $q$ such that $\sigma^L$ fixes
$E_{\rm per}$ and the divisors $\sigma^{iL}E_\infty$ have
pairwise disjoint supports for distinct $i$. This is possible
since the support meets each infinite orbit in a finite set.
Fix $m\ge1$ at least the size of $W$, so $(I-W^L)^m=0$
for every such $L$. Form
\[ f=\prod_{i=0}^m(\widetilde\sigma^{iL}P)^{(-1)^i\binom mi} . \]
Its weight is zero, so $f\in\Q(Y)^\times$. Its iterates have
degree $O(|n|^k)$ by the degree bounds on the factors.
The auxiliary weights cancel, giving
$\divi_A f=\sum_i(-1)^i\binom mi\sigma^{iL}E$.
The periodic part cancels as well.

To see why the exponent is preserved, cancel the common
$\zeta$-monomial from the even and odd products at time $n$.
Every common prime factor in $L$ comes from
$\sigma^n E_{\rm per}$ by disjointness of the infinite parts.
Such factors belong to a fixed finite set with bounded
multiplicities. Removing them changes the Newton diameter by
$O(1)$, since widths add. Before reduction the numerator has
diameter $\gg |n|^k$ from the factor $\widetilde\sigma^n P$.
Here neither the auxiliary monomial nor any monomial shift
changes diameter. Thus $f$ has exponent $k$.

Only the odd translates of $E_\infty$ contribute poles. Hence,
writing $\bar c(f)=\bar c([f:1])$, we have
\[ \bar c(f)=r_0\sum_{\substack{1\le i\le m\\ i\ {\rm odd}}}\binom mi T_A^{iL}\bar c(\Psi) . \]
Since $q\mid L$, equivariance gives
\[ D_{k,H}(\bar c(f))=r_0\,2^{m-1}D_{k,H}(\bar c(\Psi)) . \]
This proves the assertion for one tuple, with the same factor
for every chart and every choice of limits.

\step{Common periods}
Extend a basis successively along the nested spaces $V_k$,
choosing classes of tuples. Each new basis vector can be
chosen at exponent $k$ since smaller positive orders were
already included and periodic classes vanish in $\bar C_A$.
Replace each chosen tuple by its fraction as above. The
differences on the basis at each scale determine which shifts
fix every limit. Taking the least common multiple over $k$
proves Theorem~\ref{thm:fraction}(3).

Finally fix an occurring $k$ and a family $\mathcal S$. For
each of the three quantities and each shift modulo $q$ that
fails to preserve all limits at scale $k$, choose a tuple and
a chart witnessing the failure. Include one tuple of exponent
$k$ even if all shifts work. Form a Segre product using
positive integer multiplicities for this finite list. It has
exponent $k$ by additivity of degrees. For any failed shift,
the multiplicities that make it a period in the witnessing
chart lie in a proper rational linear subspace by additivity
of the differences. Some positive integer vector lies outside
this finite union, as one sees by testing $(1,t,t^2,\ldots)$
for large integers $t$. Passing from this product to its
quotient fraction gives the last assertion.
\end{proof}

\section{The scaling action and the Picard group}\label{sec:picard}

For this section we assume \eqref{eq:ring} and \eqref{eq:skew},
allowing arbitrary $B$. Take a power fixing $K$ and keep the
notation $F,B,g$. Suppose that $g$ acts by an automorphism $S$
on a smooth model $U$ of $\Q(Y)$ over $K$. We allow $U$
to be nonproper. Write
$\tau=S^*$ on functions, divisors and line bundles, using
additive notation for divisor and line bundle classes. For a
tuple $R$ we write $\divi R$ for the column of its divisors
on $U$.

\subsection{A homomorphism to the Picard group}

\begin{lemma}\label{lem:pic}
Suppose $S$ has no periodic prime divisors on $U$.
There is a unique column $D$ of integral divisors on $U$ with
\begin{equation}\label{eq:cocycle}
 \divi R=\tau D-BD .
\end{equation}
The map from the rational weight space $\Q^{1\times r}$ to
$\Pic(U)\otimes\Q$ sending $\alpha$ to $[\alpha D]$
intertwines right multiplication by $B$ with $\tau$.
The action of $B$ on its kernel has finite order.
For every homogeneous Laurent orbit $t^\alpha p(z)$ the divisor
$E=\alpha D+\divi p$ is effective.
\end{lemma}

\begin{proof}
Write $\sigma^n t=t^{B^n}R_n$. The support of
$\divi R_n$ has uniformly bounded cardinality. Indeed choose a model of $K$
over $\Q$ and spread out $U$ over an open of that model.
Its total space and the $z$ torus have the same function field,
so they have isomorphic dense opens. All but finitely many
prime divisors of $U$ meet the resulting open in the generic
fiber. Their closures give distinct prime divisors of the $z$
torus, with the same orders on $\Q(Y)$, and hence distinct
primes on the product torus with coordinates $(t,z)$. The orders
of $R_{n,i}$ there are those of $\sigma^n t_i$. By localization
these occur in $\divi_A(\sigma^n t_i)$, whose support has
constant cardinality.

On a prime orbit indexed by $P_j=\tau^jP_0$ let $c_j$ be the
column of coefficients of $\divi R$, supported on $a\le j\le b$.
The relation $R_{n+1}=R_n^{B}\tau^n R$ follows by composing
the skew product, with the matrix acting as in \eqref{eq:skew}.
For $b\le j\le a+n-1$ the column in $\divi R_n$ at $P_j$ equals
\[ \sum_{i=0}^{n-1} B^{n-1-i}c_{j-i}=B^{n-1-j}\sum_{\ell=a}^b B^\ell c_\ell . \]
The last sum must vanish, or every index in this growing interval
would occur. Starting with $d_j=0$ for $j<a$, the recursion
$d_j=B^{-1}(d_{j-1}-c_j)$ therefore gives
$d_b=-B^{-b-1}\sum_{\ell=a}^b B^\ell c_\ell=0$.
This gives a finitely supported integral solution on the orbit.
It is unique since a finitely supported solution of the
homogeneous recursion on an infinite orbit is zero. Only
finitely many orbits meet $\divi R$. This proves
\eqref{eq:cocycle} and equivariance. Telescoping gives
\[ \divi R_n=\tau^nD-B^nD\qquad(n\in\Z) . \]

For a weight in the kernel choose a positive multiple $\alpha$
that is integral and satisfies $\alpha D=\divi h$. We can do
this by clearing denominators and then killing torsion.
Let $v=t^\alpha/h$. Then
\[ \sigma^n v=t^{\alpha B^n}H_n,\qquad H_n=R_n^\alpha/\tau^n h,\qquad \divi H_n=-\alpha B^n D . \]
Thus all $H_n$ are units on a common affine open of $U$
chosen away from the support of $D$. Every
infinite-orbit prime of $A$ has order zero on $K^\times$, since
the divisor of a fixed function has finite support. Away from
finitely many such primes the $t_i$ have order zero and a
fixed finite set of generators of the affine ring over $K$
have nonnegative order. At each remaining prime both $H_n$
and its inverse then have nonnegative order for all $n$.
Thus the infinite-orbit part of $\divi_A(\sigma^n v)$ stays in
a fixed finite set. A nonzero order would travel through an
infinite set of primes, so this part is empty. A power fixes the divisor
of $v$, so a further power fixes $v$ by \eqref{eq:ring}. Comparing
$t$-weights gives $\alpha B^j=\alpha$ for some $j>0$. Apply this
to a basis of the kernel.

Finally the divisor on $U$ of the coefficient of $t^{\alpha B^n}$
in $\sigma^n(t^\alpha p)$ is $\tau^n E-\alpha B^nD$.
A negative component of $E$ would eventually leave both the
support of $D$ and the finite exceptional list of primes of $U$.
It would give a pole of a Laurent polynomial on the torus.
\end{proof}

\subsection{Abelian torsors and the largest Jordan block}

Take the return of Theorem~\ref{thm:abelian} and set $U=Z$. Over $\bar K$, choose an origin
and write the induced automorphism of the abelian variety $C$
as $S(P)=(I+M)P+Q$. Changing the origin changes $Q$ by an
element of $MC$ and leaves $M$ unchanged. Since $S$ is defined
over $K$, so are $M$ and the abelian subvarieties $C_j=M^jC$.
Projecting the translation cocycle of the torsor along
$C\to C/C_j$ defines the quotient torsor $Z/C_j$ over $K$.
The subvarieties $C_j$ and the index $p$ are independent of
the return. Indeed $(I+M)^a-I$ is $M$ times an isogeny
commuting with $M$ for every $a>0$, since the second factor
is $aI$ plus a nilpotent endomorphism. Any two returns have
a common power.

We say a divisor is \emph{invariant under $C_j$} if translation
by every geometric point of $C_j$ fixes it. Each component of
such a divisor is invariant, since $C_j$ is connected. The
components are inverse images of divisors on the quotient,
with multiplicity one for the pullback of a prime, since the
quotient map is smooth with geometrically integral fibers.
In particular for $f\in K(Z)^\times$,
\begin{equation}\label{eq:descent}
 \divi f\text{ is invariant under }C_j
 \quad\Longleftrightarrow\quad f\in K(Z/C_j)^\times .
\end{equation}
Indeed in the forward direction the divisor misses the generic
fiber. There $f$ is a regular unit, hence constant over the
function field of the quotient by properness and geometric
integrality. The converse follows by pullback.

No positive power of $S$ fixes a nonconstant rational function
over $\bar K$. Over $K$ this holds by the choice of the field.
Over a finite extension expand a function in a basis of the
extension. Geometric integrality makes the basis independent
over $K(Z)$, so invariance holds coefficient by coefficient.
In particular the image of $Q$ generates a Zariski dense
subgroup of $C/MC$. Otherwise quotienting further by the
identity component of its closure would give a positive-dimensional
quotient on which some power of $S$ acts trivially.

For a nonzero effective divisor $E$ on $Z$ let $\ell(E)$
be the largest $j$ for which $E$ is not invariant under $C_j$.
It exists since $C_0=C$ and $C_p=0$.

\begin{lemma}\label{lem:cube}
On $\Pic(Z)\otimes\Q$ we have $(\tau-I)^{2p}=0$.
For a nonzero effective divisor $E$ the polynomial
$n\mapsto\tau^n[E]$ has degree $2\ell(E)+1$. In particular
there are no periodic prime divisors.
\end{lemma}

\begin{proof}
We may check line bundle identities over $\bar K$.
Indeed triviality of a line bundle on a proper geometrically
integral variety can be checked after field extension by
base change for global sections of the bundle and its inverse.
Write
$U_n=(I+M)^n$ and $Q_n=\sum_{i=0}^{p-1}\binom n{i+1}M^i Q$.
Then $S^n(P)=U_n P+Q_n$. For a line bundle $L'$ let
$\phi_{L'}(x)=t_x^*L'-L'$ in the dual abelian variety $C^\vee$,
where $t_x$ denotes translation. The theorem of the square
makes $\phi_{L'}$ a homomorphism with values in $\Pic^0(C)$,
the group of line bundles algebraically equivalent to zero.
On this group pullback by $U_n$ is the dual homomorphism
$U_n^\vee$, additive in $U_n$
\cite[Theorem~6.7, \S9 and Proposition~10.1]{Milne}. Thus
\[ (S^n)^*L'=U_n^*L'+U_n^\vee\phi_{L'}(Q_n) . \]
Pull back the theorem of the cube \cite[Corollary~6.4]{Milne}
along $(V_1,V_2,V_3):C\to C^3$ for three endomorphisms of $C$.
For $V\mapsto V^*L'$ the second difference in directions
$V_1,V_2$ at $V_3$ equals that at zero. Thus the second
difference is biadditive and the map is at most quadratic on
the lattice generated by $I,M,\ldots,M^{p-1}$. Since
$U_n=\sum_{i=0}^{p-1}\binom ni M^i$, the first term has
degree at most $2p-2$ in $n$. The second has degree at most
$2p-1$. Taking the $2p$th difference proves
the nilpotence assertion.

Let $L'=\mathcal O(E)$, $\ell=\ell(E)$ and $T=M^\ell$.
The divisor $E$ descends modulo $C_{\ell+1}$. We may
therefore truncate both binomial expansions after $M^\ell$
when computing its pullback. The degree is at most $2\ell+1$,
and only the product $\binom n\ell\binom n{\ell+1}$ can
contribute in that degree. Thus
\[ (\tau-I)^{2\ell+1}[E]=\binom{2\ell+1}{\ell}\,T^\vee\phi_{L'}T(Q) . \]

We show that the homomorphism $T^\vee\phi_{L'}T$ is nonzero.
Some component of $E$ dominates $C/TC$, since otherwise every
component would be the inverse image of a prime divisor on
that quotient, contrary to the definition of $\ell$.
A general translate of $TC$ therefore meets $E$ in a nonempty
proper divisor. For general $a$ the divisor
$D_a=(t_a\circ T)^*E$ is nonzero and effective. For its
line bundle $L_a$ we have $\phi_{L_a}=T^\vee\phi_{L'}T$,
by functoriality and the theorem of the square. If this
homomorphism vanished, $L_a$ would be translation invariant.
For addition $m:C\times C\to C$ and the two projections
$p_1,p_2$ we would have $m^*L_a=p_1^*L_a+p_2^*L_a$
\cite[Proposition~9.2]{Milne}. Pullback along $x\mapsto(x,-x)$
would make $D_a+[-1]^*D_a$ principal, impossible for a
nonzero effective divisor on a proper variety.

Finally $\phi_{L'}$ kills $C_{\ell+1}$, so
$T^\vee\phi_{L'}T$ kills $MC$. Its value at $Q$ is nontorsion
by density modulo $MC$. This proves the exact degree. A
periodic prime divisor would have a periodic class with
positive polynomial degree, which is impossible.
\end{proof}

\begin{proof}[Block sizes in Theorem~\ref{thm:abelian}]
The absence of periodic prime divisors permits us to apply
Lemma~\ref{lem:pic}. This lemma and the first assertion of
Lemma~\ref{lem:cube}
show that a power $B^j$ satisfies $(B^j-I)^{2p+1}=0$. Indeed the
first $2p$ factors send the row space into the kernel of the
class map, and one more kills that kernel.

Write $x_i=t^{\alpha_i}p_i(z)$ and
$E_i=\alpha_i D+\divi p_i$. These divisors are effective.
If all were invariant under $C_{p-1}$, so would be the divisor
of each quotient coordinate $z_j$. Indeed $z_j$ is a product
of integer powers of the $x_i$ with total weight zero, so
$\divi z_j$ is the corresponding integral combination of the
$E_i$. By \eqref{eq:descent}, all $z_j$ would descend to
$Z/C_{p-1}$. This contradicts generation of $K(Z)$ by the
$z_j$ over $K$, since $C_{p-1}\ne0$. Thus $\ell(E_i)=p-1$
for some $i$. The last nonzero difference in Lemma~\ref{lem:cube}
stays nonzero on taking a positive power of $S$,
as the leading coefficient is multiplied by $j^{2p-1}$.
Equivariance gives $\alpha_i(B^j-I)^{2p-1}\ne0$. This proves the
two possible block sizes. The generic fiber has trivial canonical
bundle. Theorem~\ref{thm:criterion} supplies the first integral,
so we can apply Theorem~\ref{thm:main} on the return. On each
progression the coordinate weights are the original weights
multiplied by a fixed power of the original scaling matrix.
They still span the weight space and their indices for the
unipotent return are unchanged. This proves the growth assertions.

The kernel of the class map is exactly the rational span of
weights of periodic homogeneous functions. One inclusion is
the kernel argument of Lemma~\ref{lem:pic}. For the other, if
$t^\alpha p(z)$ is periodic, $\alpha D+\divi p$ is fixed by a
power of $\tau$ by \eqref{eq:cocycle}. This divisor vanishes
by Lemma~\ref{lem:cube}. The image of the class map is killed
by $(\tau-I)^{2p}$ and the preceding nonzero difference occurs
in this image. Hence the largest block on the quotient weight
space has size $2p$.
\end{proof}

The same proof computes the exponent of each homogeneous Laurent orbit.
If $E=\alpha D+\divi p$ is nonzero, the orbit of its class has
degree $2\ell(E)+1$. The orbit of its weight under $B^j$ has
degree either $2\ell(E)+1$ or $2\ell(E)+2$, since one extra
difference kills the kernel. Both give the exponent $2\ell(E)+2$
in \eqref{eq:order} for the return. For $E=0$ the weight
belongs to the kernel, so the Laurent orbit is periodic by
Theorem~\ref{thm:main}.

\begin{proof}[Step one in Theorem~\ref{thm:abelian}]
Work with any return fixing $K$ and acting on $Z$ by an
affine automorphism with unipotent linear part. We already
know that $B$ is quasi-unipotent, so we can use
Proposition~\ref{prop:lift} and the proof of
Theorem~\ref{thm:fraction}(1) for this map.

Apply Lemma~\ref{lem:pic} to the enlarged scaling action $W$
before making it unipotent. By Lemma~\ref{lem:cube},
$(W-I)^{2p}$ maps the rational weight space into the kernel
of the enlarged class map. On that kernel $W$ has finite
order, say dividing $q$. Thus
$(W-I)^{2p}(W^q-I)=0$.
Since $(W^q-I)^{2p+1}=0$, we may use $N_*=W^q-I$.
For every positive exponent $k$ we have $k\ge2$, so
$N_*^{k-1}(W-I)^{2p}=0$. Thus Lemma~\ref{lem:residues} with $\ell=1$
applies to each weight separately. As explained after the
lemma, all the leading limits in Theorem~\ref{thm:fraction}(1)
then have step one.
\end{proof}

\subsection{The filtration on the function field}

Fix a return acting unipotently on the scaling torus and
with unipotent linear part on $Z$, and fixing $K$. Use $D$
from Lemma~\ref{lem:pic} for this return. For a homogeneous
function $c=t^\alpha u(z)$ write $E_c=\alpha D+\divi u$.
This divisor may have either sign, and $E_{c/c'}=E_c-E_{c'}$.
The degree bounds for sums, products and inverses show
that each $\mathcal F_j$ in Theorem~\ref{thm:abelian}(3)
is a field. Composition with finitely many fixed iterates shows
that a return gives the same field. Further returns also give
the same $D$ by telescoping \eqref{eq:cocycle} and uniqueness.

\begin{proposition}\label{prop:abfraction}
Let $f=P/Q$ with $P,Q$ nonzero and coprime in
$\Q(Y)[t^{\pm1}]$. Call each nonzero homogeneous component of
$P$ or $Q$ a \emph{term} and choose any one term $c_0$.
Then $f\in\mathcal F_j$ if and only if $E_c-E_{c_0}$ is
invariant under $C_j$ for every term $c$.
\end{proposition}
\begin{proof}
\step{Reduction to homogeneous fractions}
We first show that $f\in\mathcal F_j$ if and only if all
$c/c_0$ belong to $\mathcal F_j$. One implication follows
by dividing both sums by $c_0$. For the other, the skew
product acts by an automorphism of $\Q(Y)[t^{\pm1}]$, so
$\sigma^nP,\sigma^nQ$ remain coprime there. The reduced
polynomial pair for $f_n$ also remains coprime in this ring,
by localization. The two pairs differ by a common unit
$t^\beta v(z)$. Since distinct weights remain distinct, each
$\sigma^n(c/c_0)$ is a ratio of two homogeneous components of
the reduced pair. Taking a component simply selects monomials
in $x$, so $\deg\sigma^n(c/c_0)\le\deg f_n$.

\step{One homogeneous fraction}
Let $h=t^\alpha u(z)$ and lift $[h:1]$ by
Proposition~\ref{prop:lift}. The two lifted entries have
ratio $h^{r_0}$, a unit over $\Q(Y)$ in the Laurent variables
$(t,\zeta)$. As they are coprime in this ring, both are
units there, hence homogeneous. Take a further return making
the enlarged scaling matrix unipotent. By uniqueness the
enlarged divisor column restricts to $D$ on the original
weights. The two effective divisors of the lifted entries
therefore have difference $r_0E_h$.

These divisors have no common component. Otherwise its
translates would eventually avoid the support of the enlarged
column and the finitely many primes omitted in the comparison
with the $z$ torus in Lemma~\ref{lem:pic}. The coefficient
formula there would then give a common Laurent factor of the
two iterates, contrary to Proposition~\ref{prop:lift}.
Thus the two divisors are the positive and negative parts of
$r_0E_h$. By \eqref{eq:liftorder} and the homogeneous exponent
formula after Lemma~\ref{lem:cube}, $h\in\mathcal F_j$ precisely
when both parts are invariant under $C_j$, equivalently when
$E_h$ is invariant. Apply this to $h=c/c_0$.
\end{proof}

\begin{proof}[The growth fields in Theorem~\ref{thm:abelian}]
For $f\in K(Z)^\times$ the proposition tests invariance of
$\divi f$. By \eqref{eq:descent} this gives
$\mathcal F_j\cap K(Z)=K(Z/C_j)$. We can also read off
the weights that occur in $\mathcal F_j$. Write
$\pi_j:Z\to Z/C_j$ for the quotient map and define
\[ \Gamma_j=\{\alpha\in\Z^{1\times r}:[\alpha D]\in\pi_j^*\Pic(Z/C_j)\} . \]
Here we use the integral Picard group. Indeed a function
$t^\alpha u$ belongs to $\mathcal F_j$ precisely when
$\alpha D+\divi u$ is the pullback of a divisor on $Z/C_j$.
Such a $u$ exists exactly for $\alpha\in\Gamma_j$, since
every line bundle on the smooth quotient has a divisor
representative.

Choose nonzero homogeneous $h_1,\ldots,h_s\in\mathcal F_j$
whose weights form a basis of $\Gamma_j$. Then
\[ \mathcal F_j=K(Z/C_j)(h_1,\ldots,h_s) . \]
Indeed every homogeneous function in $\mathcal F_j$ is a
Laurent monomial in the $h_i$ times an element of
$\mathcal F_j\cap K(Z)$. By the reduction in the proposition
these functions generate $\mathcal F_j$. Distinct monomials
in the $h_i$ have distinct weights, proving algebraic
independence over $K(Z/C_j)$. In particular
$\operatorname{trdeg}_K\mathcal F_j=\dim(C/C_j)+\operatorname{rank}\Gamma_j$.

To see that $\mathcal F_j$ is relatively algebraically closed
in $\Q(X)$, let $f\in\Q(X)^\times$ be algebraic over it.
Choose a polynomial relation for $f$ over $\mathcal F_j$ with
nonzero constant and leading coefficients.
Iterate the relation and clear denominators. The polynomial
coefficients have degrees $O((1+|n|)^{2j})$. The coprime
numerator and denominator of $f_n$ divide the constant and
leading coefficients, respectively. Thus $f\in\mathcal F_j$.

Finally the fields $K(Z/C_j)$ strictly increase from $K$ to
$K(Z)$. Indeed $C_j=C_{j+1}$ would imply $C_j=M^a C_j$ for
every $a$, impossible for $j<p$. Theorem~\ref{thm:fraction}
now gives exponent $2j$ on each successive difference of
these fields, and the map degree bound excludes larger orders.
\end{proof}

\subsection{Torus translations and curve quotients}

\begin{proposition}\label{prop:torus}
Assume \eqref{eq:ring} and \eqref{eq:skew}. Suppose that after
a return fixing $K$, a model of $\Q(Y)$ over $K$ is a torsor
under an algebraic torus and the action is translation.
Then $B$ has finite order and $\deg F^n=O(1+|n|)$.
\end{proposition}
\begin{proof}
The translation generates a Zariski dense subgroup over
$\bar K$, as in the abelian case. Thus no prime divisor is
periodic. A finite splitting field $K'$ makes the torsor
$U$ a split torus, whose Laurent ring is factorial. Taking
norms gives $\Pic(U)\otimes\Q=0$. Hence $B$ has finite order
by Lemma~\ref{lem:pic}. Its kernel argument gives, for each
$i$, a periodic function $t_i^{m_i}/h_i$ with $m_i>0$ and
$h_i\in\Q(Y)^\times$. It suffices to bound the degree growth
of functions on $Y$.

Over the finite splitting field $K'$ the translation multiplies
each torus coordinate by an element of $K'^\times$. An iterate
of a fixed function is a quotient of two finite sums of terms
$c\lambda^n$ with $\lambda\in K'^\times$ and $c\in K'\otimes_K\Q(Y)$.
This tensor product is a field by geometric integrality.
In a fixed basis over $\Q(Y)$ the corresponding multiplication
matrices have entries of degree $O(1+|n|)$. Indeed one clears
a common denominator before taking powers of each fixed matrix
or its inverse. Inverting the denominator matrix by cofactors
preserves the bound. This proves the claim for functions defined
over $\Q(Y)$. Composition with the finitely many remaining
powers of $F$ proves the assertion in the original time.
\end{proof}

\begin{corollary}\label{cor:curve}
Assume \eqref{eq:ring} and \eqref{eq:skew} and suppose
$\dim Z=1$. Then $Z$ has genus zero or one. In genus zero,
the projective degree and the maximum coordinate Mahler measure
have linear growth. In genus one both have quadratic growth, and
every nonperiodic rational function has quadratic
degree and height growth in every chart.
\end{corollary}
\begin{proof}
After a return the automorphism $S$ of the smooth projective
curve fixes $K$ and preserves the relative differential $\omega$
of Section~\ref{sec:criterion}. It has infinite order by the definition of $K$.
Curves of genus at least two have finite automorphism group.
In genus one a power is a translation on the torsor under
the Jacobian. Theorem~\ref{thm:abelian} gives $p=1$, so two
is the only positive exponent by Theorem~\ref{thm:fraction}
for a return.

In genus zero every pole of $\omega$ is simple by the residue
calculation in Section~\ref{sec:criterion}. The differential has at least two
geometric poles and cannot have more, since an automorphism
of the projective line fixing three points is the identity.
After a power $S$ fixes both. Their complement is a torsor
under the one-dimensional torus fixing the two points
individually, and $S$ acts by translation. Indeed over a
splitting field the two points become $0,\infty$ and the
action is multiplication. The torus and its simply transitive
action on the complement descend since the pair is defined
over $K$. Proposition~\ref{prop:torus} and the quadratic
gap theorem \cite[Theorem~A]{Gap} give linear growth.
The measure of $x_1\cdots x_d$ under iteration is the sum of
the nonnegative coordinate measures, hence comparable to
their maximum.
\end{proof}

\section{Applications and sharpness}

\subsection{Somos--4 and its quotient}\label{sec:somos}

For the recurrence in the introduction the initial cluster
and its four neighbors give \eqref{eq:ring}
\cite[Example~4.4]{Gap}. The scaling $(a,b)\mapsto(ab,b)$
has one block of size two. In the quotient coordinates
$u=u_0$, $v=u_1$ the shift and an integral are \cite[\S4]{Hone}
\[ (u,v)\longmapsto\left(v,\frac{1+v}{uv^2}\right),\qquad J=uv+u^{-1}+v^{-1}+(uv)^{-1} . \]
Since $0$ is interior to $\Newt(J)$, Theorem~\ref{thm:main}
gives $m(S_n)\sim\gamma n^2$ with $\gamma>0$.

To compute degrees, fix a direction $w$ and write $d_n=h_{S_n}(w)$.
Then $d_{n+2}-2d_{n+1}+d_n=h_{u_n}(w)$.
The pair of consecutive second differences evolves by the map
$T(a,b)=(b,\max(b,0)-a-2b)$ \cite[Example~3.6]{FH},
since the recurrence is subtraction-free.
The map $T$ advances five places cyclically in the list
\[ (1,0),\ (0,1),\ (-1,2),\ (-1,1),\ (-1,0),\ (0,-1),\ (1,-1),\ (2,-1) . \]
For $w=-e_i$, $0\le i\le3$, the starting pairs are
$(-1,0),(2,-1),(-1,2),(0,-1)$. The first coordinates in
one cycle sum to one, so $d_n=n^2/16+O(1+|n|)$ in each
direction. Since $h_{S_n}(\one)=1$, the degree is eventually
one plus the sum of these four supports, hence asymptotic to
$n^2/4$. Its second differences repeat as
$0,0,2,-1,1,1,-1,2$ starting at residue zero. Thus the
least eventual quasiperiod is eight.

The four initial variables are pairwise nonassociate primes
in the upper algebra by Corollary~\ref{cor:lp} and its proof.
By shift invariance and localization,
$(S_nS_{n+2},S_{n+1}^2)$ is a coprime Laurent pair for $u_n$.
Each entry has support asymptotic to $n^2/8$ at each $-e_i$,
so \eqref{eq:tupledegree} gives $\deg u_n\sim n^2/2$.
For any coprime integral Laurent pair $(A,B)$ with $f=A/B$,
reduction changes it only by a signed monomial. Thus
\begin{equation}\label{eq:ratioheight}
 \mathcal H_x(f)=m(B)+\int_{\T^d}\max(0,\log|f|)\,d\mu .
\end{equation}
By \eqref{eq:logquot} the integral for $u_n$ is $O(\log(2+|n|))$,
as is $m(u_n)$. Hence $\mathcal H_x(u_n)\sim 2\gamma n^2$.

\subsection{Quadratic and quartic growth in one mutation loop}\label{sec:quartic}

Consider the seed of a Laurent phenomenon algebra
\cite[\S2]{LP} with variables $(a,b,c,d,e,f,g,s)$ and exchange
polynomials
\[
\begin{array}{ll}
 E_a=b^2s^2+cde^2f^2g^2, & E_b=a^2s^2-c^2d^2efg^2,\\
 E_c=E_e=s+abg, & E_d=E_f=s-abg,\\
 E_g=b^2cd+a^2ef, & E_s=L_0^2+a^2b^4cd-a^4b^2ef,\qquad L_0=cdef .
\end{array}
\]
The binomials are irreducible by primitivity of their exponent
differences. As a quadratic in $c$, the last polynomial is
primitive and its discriminant is $a^4 b^2 d^2(b^6+4e^3 f^3)$,
which is not a square.

Mutate at $f,e,b,s,d,s,b$ with the signs below and reorder
as $(c,g,b,a,f,e,d,s)$. Write $\sigma$ for this substitution,
$a_n=\sigma^n a$ and $u_n=-a_{n-1}a_{n+1}/a_n^2$.

\begin{proposition}\label{prop:quartic}
The iterates satisfy
$a_{n-1}a_{n+2}^2+a_n^2a_{n+3}=-4a_{n+1}^3$.
With $J=(u_0u_1)^2/4-u_0-u_1$, the field of periodic
functions is $\Q(J)$. The field of functions of at most
quadratic degree growth is
$\Q(a_{-1},a_0,a_1,a_2)$, generated equally by any four
consecutive iterates. Every function outside it has quartic
growth. In each cluster, for some $\gamma>0$, the leading
Mahler coefficients of $a,c,d$ are $4\gamma$, those of
$b,e,f,g$ are $\gamma$ and that of $s$ is $2\gamma$.
The degree coefficients have the same ratios.
\end{proposition}

\begin{proof}
\step{The loop}
Replace $i$ by $\widehat E_i/i$ using the current variables.
\[
\begin{array}{cl}
\toprule
 i & \widehat E_i\\
\midrule
 f &(s-abg)/d\\
 e &-(s+abg)/c\\
 b &-cdg^2-a^2ef\\
 s &L_0^2+a^2g^4cd-a^4g^2ef\\
 d &(s-abg)/e\\
 s &(-c^2f^2eb^2+ag^3cdb+a^2d^2fe^2)/g\\
 b &(cdg+s)/f\\
\bottomrule
\end{array}
\]
Initially the normalization divides $E_c,E_d,E_e,E_f$ by
$e,f,c,d$, respectively. Applying the exchange rule
\cite[\S2.2]{LP} gives the table and returns the initial
polynomials in the new order up to signs. For example, after
step four the exchanges at $d,e$ both equal $s-abg$ up to
sign, giving the divisor $e$ in step five. Consecutive
mutations have distinct indices, so we can choose the sign
of the next exchange at each step. The final exchange at $b$
already has numerator $s+cdg$, precisely the reordered $E_c$.
We choose the remaining signs to recover the seed.

Use scaling coordinates $(a,b,c,e,g)$ and quotient coordinates
\[ u=-cd/a^2,\qquad w=ef/b^2,\qquad h=sab/(L_0g) . \]
The permutation gives $d=a_{-1}$ and $c=a_1$, so $u=u_0$.
These coordinates give a monomial basis up to a sign. All exchanges are
homogeneous. Tracking the weights through the table gives
\[ B=\begin{pmatrix} 0&0&1&0&0\\0&0&0&0&1\\-1&0&2&0&0\\-1&-1&1&1&1\\0&-2&2&1&2 \end{pmatrix}. \]
In particular $(B-I)^4=0$. The weights of $a,c,d$ have $s(\alpha)=1$
and the other five have $s(\alpha)=3$.

\step{The first integral}
Set
\[ z=(1-u^{-2}w^{-1}-u^{-1}w^{-2})/h,\qquad \alpha=(z+(u-w)h)/2,\qquad \beta=(z-(u-w)h)/2 . \]
For $J_*=\alpha^2-u-u^{-2}=\beta^2-w-w^{-2}$ the points
$Q=(u,u\alpha)$, $R=(w,w\beta)$ and $P=(0,1)$ lie on
$Y^2=X^3+J_*X^2+1$ with origin $O$ at infinity. The loop acts by $(Q,R)\mapsto(Q+P,R+Q)$.
Indeed, with $\ell=(w\beta-u\alpha)/(w-u)$, substitution of
$d=-ua^2/c$, $f=wb^2/e$, $s=-uwhabg$ in the table gives
\[
 \begin{aligned}
 u'&=-2(\alpha-1/u)/u,& w'&=uw\big(h^2-(uw)^{-2}\big),\\
 (w'-u')h'&=\beta'-\alpha',&
 \alpha'&=1/u-\alpha-1/u',\qquad
 \beta'=-\ell+u(\ell-\alpha)/w'.
 \end{aligned}
\]
These are the chord formulas with slopes $\alpha-1/u$ and
$\ell$. Hence $J_*$ is invariant. The first formula gives
$\alpha=1/u-uu'/2$, so $J_*=(uu')^2/4-u-u'=J$. Comparing
the two expressions for $\alpha'$ gives
\[ 1/u'-u'u''/2=uu'/2-1/u',\qquad u+u''=4/(u')^2 . \]
Substituting $u_n=-a_{n-1}a_{n+1}/a_n^2$ gives the asserted
recurrence, which determines either outer term from the other four.

In the expansion
\[ 4J=z^2-2(u+w+u^{-2}+w^{-2})+h^2(u-w)^2 \]
the four middle monomials give positive support in every
direction nonzero on $u$ or $w$, and the powers $h^{\pm2}$
cover the remaining nonzero directions. Corollary~\ref{cor:lp}
now gives the growth exponents in every cluster.

\step{Comparing the two orders}
For $v=(-1,0,1,0,0)$ and $N=B-I$, the vectors
$\eta(i)$ in \eqref{eq:leadweight} all lie on one ray.
Write $\alpha_i$ for the weight of $i$. In a fixed cluster,
Proposition~\ref{prop:grading} gives the last column with
$\gamma=\lambda(v/8)>0$.
\[
\begin{array}{ccccc}
\toprule
 i & k & \alpha_i N^{k-1} & \eta(i) & \gamma_i\\
\midrule
 a,c,d   & 2 & v  & v/2 & 4\gamma\\
 b,e,f,g & 4 & 3v & v/8 & \gamma\\
 s       & 4 & 6v & v/4 & 2\gamma\\
\bottomrule
\end{array}
\]
The same dilations relate the limiting Newton polytopes,
hence also the degree coefficients by Proposition~\ref{prop:degree}.

\step{The two quotient functions}
The quotient is birational over $\Q(J)$ to the product of
two copies of the elliptic curve, since
$h=(\alpha-\beta)/(u-w)$ recovers the third coordinate.
Quartic growth rules out relative dimension zero or one
over the periodic field, by Lemma~\ref{lem:pic} on a point
and Corollary~\ref{cor:curve}, respectively. Thus $K=\Q(J)$
by geometric integrality. The map fixes $K$ and its linear
part is $I+M$ with $M(Q,R)=(O,Q)$, so $p=2$ in
Theorem~\ref{thm:abelian}.
Since $u$ descends to the first factor and $w$ does not,
their exponents are two and four, respectively, with step
one in every chart.

The pairs $(-cd,a^2)$ and $(ef,b^2)$ stay coprime in every
cluster Laurent ring by Corollary~\ref{cor:lp} and localization.
Thus \eqref{eq:logquot} and \eqref{eq:ratioheight} give, for
$w_n=\sigma^n w$,
\[ \mathcal H_x(u_n)\sim 8\gamma n^2,\qquad \mathcal H_x(w_n)\sim 2\gamma n^4 . \]
Both ratios have Mahler measure $O(\log(2+|n|))$ in every chart.

\step{The quadratic growth field}
Consider $U=e/(ab)$, whose weight is fixed by $B$. Write
$[Q=T]$ for the divisor where $Q=T$,
and similarly for $R$ and $Q+R$. We claim that
\[ E_U=[R=-P]-[R=O]-[Q=O] . \]
By \eqref{eq:cocycle} it suffices to check
$(\tau-I)E_U=\divi(U'/U)$, since no prime divisor is
periodic. With $\ell_0=(Y-1)/X$ the table gives
\[ U'/U=h+1/(uw)=\frac{\ell_0(Q)-\ell_0(R)}{u-w} . \]
The functions $\ell_0$ and $X$ have pole divisors $[-P]+[O]$
and $2[O]$. Each has degree two. Their differences vanish
simply on the diagonal, with residual zeros $[Q+R=-P]$ and
$[Q+R=O]$, respectively, by the chord law. Subtraction gives
the claimed divisor identity.

Since $u$ is nonperiodic, $P$ is nontorsion. The restriction
of $E_U$ to a general fiber of the first projection has
class $[-P]-[O]$, also nontorsion. Indeed $T\mapsto[T]-[O]$
is additive by the chord law and injective since there is
no function of degree one. Pullbacks from the first factor
restrict trivially, excluding every nonzero multiple of the
weight of $U$ from $\Gamma_1$.

Now $\Gamma_1$ contains the weights of $a,c$ and is stable
under $N=B-I$. Modulo those two weights the action of $N$
on the remaining coordinates $b,e,g$ is
\[ (i,j,k)\longmapsto(-i-j-2k,k,i+j+k) . \]
Its kernel is generated by $(-1,1,0)$, the image of the
weight of $U$. Any nonzero image of $\Gamma_1$ would meet
this kernel nontrivially by nilpotence. Subtracting weights
of $a,c$ would then give a forbidden multiple of the weight
of $U$. Thus $\Gamma_1$ is generated by the weights of $a,c$.
The weight of a periodic homogeneous function lies in
$\Gamma_0\subseteq\Gamma_1$ and is fixed by $B$, so it lies
in $\Q v$. The table gives $\operatorname{im}N^3=\Q v$.
If $\Gamma_0\ne0$, then $N^3$ vanishes on the quotient by
$\Q\Gamma_0$, contradicting the block of size four in
Theorem~\ref{thm:abelian}(1). Thus $\Gamma_0=0$.

It follows that $\mathcal F_0=\Q(J)$ and
$\mathcal F_1=\Q(J)(u,\alpha,a,c)=\Q(u,\alpha,a,c)$.
Indeed $u,u'$ recover $\alpha$ and conversely $u,\alpha$
recover $u'$. Since $u=-a_{-1}c/a^2$ and $u'=-aa_2/c^2$,
we obtain $\mathcal F_1=\Q(a_{-1},a_0,a_1,a_2)$. All functions
outside this field have exponent four by Theorem~\ref{thm:abelian}.
\end{proof}

\subsection{Sharpness of the period bound}\label{sec:sharp}

To realize a prescribed period we cycle through independent
copies of a quotient and change the chart on just one copy.
We multiply the scaling coordinates across the copies so
that the scaling matrix remains unipotent.

\begin{lemma}\label{lem:cyclic}
Suppose $F$ satisfies the hypotheses of Theorem~\ref{thm:main},
$C_A=0$ and $\sigma$ preserves the Gauss order at every rational prime.
Take $\ell\ge2$ independent copies, indexed cyclically. Apply
$F$ in each copy and shift the copy index by one. Restrict
the pullback to the field with coordinates
\[ s=\prod_{i=1}^\ell t^{(i)},\qquad z^{(1)},\ldots,z^{(\ell)} , \]
where $(t^{(i)},z^{(i)})$ are the tuples in copy $i$. In any monomial
basis of this smaller torus with nonnegative exponents in the
original variables, the restricted map satisfies the hypotheses
of Theorem~\ref{thm:main} with a ring for which $\rho_2\mid\ell$.
Its boundary primes with infinite orbit correspond bijectively
to the copies of those of $A$.
\end{lemma}

\begin{proof}
Such a basis exists. The product of all original variables
over all copies is a primitive character of the smaller torus.
Complete it to a basis and multiply the other characters by
large powers of it. Since the smaller basis extends to a
monomial basis of the full torus, intersection with the full
Laurent ring gives the smaller Laurent ring. The new scaling
matrix is $B$ on $s$, and the quotient is the product of the
$g$ followed by cyclic permutation. The logarithmic Jacobian
is therefore $\pm1$. The product $\prod_i J(z^{(i)})$ has
positive weight in every nonzero direction by additivity.

\step{The ring}
In the full field intersect the rings obtained from $A$ in
each copy by adjoining the other variables and their inverses.
Equivalently we impose integrality in the full Laurent ring
and nonnegative order at every boundary prime of each copy,
extending its order by the Gauss rule in the other copies.
This follows by testing coefficients. The intersection is
invariant under $F$ in any one copy. For the changed copy
this follows from $\sigma A=A$, which also ensures Laurentness
of the result. The boundary orders of the other copies are
preserved because the substitution is birational over their
residue fields. In positive residue characteristic this follows
by reducing the map and its inverse at the corresponding
rational prime, where both preserve the Gauss order.

Intersecting with the smaller field gives an invariant Krull
ring $A'$ satisfying \eqref{eq:ring}. The units are signs by
testing each copy. We have imposed only finitely many discrete
valuation conditions on the smaller Laurent ring. Every
boundary order comes from one of them up to normalization.
Indeed localize this finite intersection at a boundary prime
of height one. The Laurent ring then becomes the field since
a variable in that prime is inverted. Some remaining valuation
ring must equal the localized discrete valuation ring, since
the latter has no proper overring other than the field.

\step{Transport of prime orders}
Consider the primes of $A$ with infinite orbit occurring in
divisors of homogeneous functions $t^\alpha p(z)$. This set
is invariant in both directions and includes all boundary
primes with infinite orbit. Off the boundary these primes
have primitive Laurent equations in $z$ alone. In copy $i$
such an equation gives the same normalized order on the
smaller Laurent ring since $z^{(i)}$ is part of a monomial basis.
For any finite list of the primes in question we can translate
them all off the boundary at once. Translating back, their
extensions to the full field restrict to distinct normalized
height-one orders on $A'$. Here transport commutes with Gauss
extension since the other copies act birationally on residue
fields. Boundary orders stay on the boundary since they are
positive on the product of all original variables. Periodic
orders restrict to periodic orders. This proves the bijection.

\step{The class action}
Work in $C_{A'}$ modulo the span of the classes of periodic
primes. For a homogeneous function $y$ in copy $i$ let
$D_i(y)$ be the sum of the classes of the restricted primes
just described, weighted by their orders on $y$. Thus
$T_{A'}D_i(y)=D_{i+1}(\sigma y)$. For $y=p(z)$ the sum is
zero since it represents the principal divisor of $p(z^{(i)})$
modulo periodic primes. Indeed all its orders off the boundary
follow from Laurent factorization, and the boundary orders
follow from the bijection.

Since $C_A=0$, the divisors of the original characters span
the boundary divisors over $\Q$. Projecting to the infinite
orbits in each copy shows that the $D_i(t^\alpha)$ generate
the quotient of $C_{A'}$. By \eqref{eq:skew},
$T_{A'}D_i(t^\alpha)=D_{i+1}(t^{\alpha B})$. Thus $T_{A'}^\ell$
is unipotent on this quotient. On the discarded subspace
$T_{A'}$ has finite order since it is spanned by finitely many
periodic vectors. Hence eigenvalues whose $\ell$th power differs
from one have only blocks of size one.
\end{proof}

\begin{proposition}\label{prop:sharp}
Let $k>0$ be any exponent occurring in Theorem~\ref{thm:fraction}
and let $\ell\ge2$. There exists a system satisfying the hypotheses
of Theorem~\ref{thm:main} with $\rho_k=\rho_2=\ell$ and a quotient
fraction of exponent $k$ whose leading degree and height
coefficients both have least period $\ell$ in the same chart.
\end{proposition}

\begin{proof}
\step{Preparing the map}
By Proposition~\ref{prop:least}, for a system realizing $k$
we may choose $f\in\Q(Y)^\times$ of exponent $k$.
Apply Proposition~\ref{prop:lift}. The enlarged ring $\widetilde A$
has zero rational class group. Indeed it is the intersection
of $L[\zeta^{\pm1}]$ with the Gauss valuation rings of the
original boundary primes, by the definition of its summands.
Thus the enlarged boundary orders come from these primes by
the localization argument above. The order vectors of $x$
together with those of $\zeta$, given by the divisors in
$\Delta$, span the full space of boundary divisors over $\Q$
by the choice of $\Delta$. They still span on restriction to
the enlarged boundary.

Take a return with unipotent scaling matrix that fixes all
Gauss orders at rational primes. Each has finite orbit, and
only finitely many can move since the boundary is finite.
The lift leaves $Y$ unchanged and the return preserves the
exponent of $f$. Write $F,A,t,z$ for the resulting map, ring
and coordinates.

\step{Separating one residue}
In the $z$ variables write a reduced pair for $f_n$.
It is also reduced after adjoining $t$. Since $C_A=0$,
Theorem~\ref{thm:fraction} gives step one. In some coordinate
$z_j$ the width $w_n$ of the union of the two supports
therefore satisfies $w_n\sim c|n|^k$ for some $c>0$.
Apply Lemma~\ref{lem:cyclic} and start $f$ in copy one.
At time $n$ the fraction is $f_n$ in copy $1+n$ modulo $\ell$.
Use the coordinates of the lemma and make the substitution
$z^{(\ell)}_j\mapsto 2^D s_1^D z^{(\ell)}_j$ in the last copy only,
for a positive integer $D$.
A scaling coordinate $s_1$ exists since $k>0$.

Only the residue $n\equiv \ell-1\bmod\ell$ changes. For this
residue the width in $s_1$ is $Dw_n$, giving at least that
degree. Indeed the substitution is an automorphism of the
rational Laurent ring, so only integer content and a common
monomial can be removed. The minimum $z_j$-exponent was zero.
A nonzero coefficient there is unchanged, and its logarithmic
absolute value is $O(|n|^k)$ independently of $D$, by
\eqref{eq:jensen} and the original degree and height bounds.
This bounds the logarithm of the new common content.
On the opposite face, a vertex coefficient gains a factor
$2^{Dw_n}$. Jensen's inequality at that vertex therefore
gives height at least $Dw_n\log 2-O(|n|^k)$, with the same
independence of $D$.

For large fixed $D$ both leading coefficients on this
residue exceed those on every other residue. Both have
period $\ell$ by Lemma~\ref{lem:cyclic} and
Theorem~\ref{thm:fraction}(3), so $\ell$ is their least period.
Consequently $\ell\mid\rho_k\mid\rho_2\mid\ell$ for the constructed
system.
\end{proof}

\step{Two questions}
Can one determine the least common step in
Theorem~\ref{thm:fraction}(1) directly from $F$ and the
boundary divisors, without computing limits? The proof of
Proposition~\ref{prop:least} gives a finite family of functions
but does not tell us how to find a basis of each $V_k$.
Under the assumptions on $F$ in Theorem~\ref{thm:main}, can one
replace the logarithmic bound in \eqref{eq:logquot}
by a uniform bound in $n$ at each fixed radius?

\appendix
\section{Local logarithms and Gauss orders}\label{app:local}

We prove Lemma~\ref{lem:local}. The main point is that averaging
a polynomial valuation approximates its Gauss order with an
error, relative to its degree, that tends to zero as the
residue field grows.

Let $E$ be a finite unramified extension of $\Q_\ell$,
let $\mathcal O$ be its valuation ring, and let $q_E$ be
the size of its residue field. Use the valuation $\nu$ with
$\nu(\ell)=1$ and the absolute value $|a|=\ell^{-\nu(a)}$.
Use additive Haar probability on $\mathcal O^d$ and extend
$\nu_G$ to coefficients in $E$ by the same minimum rule.

\step{Local estimates}
For every nonzero polynomial $P$ of degree at most $D_*\ge1$,
\begin{equation}\label{eq:gauss}
 0\le\int_{\mathcal O^d}\nu(P(x))\,dx-\nu_G(P)
        \le dD_* /(q_E-1) .
\end{equation}
In one variable factor $P$ over an algebraic closure and use
Gauss multiplicativity. A root of negative valuation contributes
only its valuation. For any integral root $\beta$, even over
a larger field, we have
$\Pr(\nu(x-\beta)>i)\le q_E^{-i-1}$ for $i=0,1,\ldots$.
Indeed any two such $x$ differ by an element of
$\ell^{i+1}\mathcal O$. Integrating this tail gives the bound.
In several variables integrate in one coordinate first. The
minimum valuation of its coefficient polynomials is at most
the valuation of one with Gauss order $\nu_G(P)$. Induction
gives \eqref{eq:gauss}. The same tail bound and the triangle
inequality give $\|\nu(P)-\nu_G(P)\|_p\ll_{E,p}D_*$
for every finite $p\ge1$.

For $z\in\mathcal O^d$ and $m\ge0$ we also have
\[ \|\nu(P(x+\ell^m z))-\nu(P(x))\|_{L^p(\mathcal O^d)} \ll_{E,p} D_* q_E^{-m/p} . \]
Change one coordinate at a time. For a single root, the
difference of the valuations equals the difference of their
positive excesses above $m$, by the ultrametric inequality.
The tail bound starting at $m$ gives the stated estimate for
each excess. Summing over roots and integrating in the other
coordinates proves the claim.

Consequently the functions $(\nu(P)-\nu_G(P))/D_*$, $D_*\ge1$,
are relatively compact in each such $L^p$. Indeed the averages
on residue classes approximate them uniformly in norm and
lie in a bounded subset of a finite-dimensional space.

We apply these estimates on the quotient torus over $E$.
As in Lemma~\ref{lem:prob}, multiply multiplicative Haar
measure by $(1+|J|)^{-\delta/2}$ and normalize. We obtain
an invariant probability with an $L^2$ density relative to
a probability having independent uniform units and exponentially
decreasing weights on the valuation vectors. Indeed, for a
fixed valuation vector write the coordinates as powers of
$\ell$ times units. For polynomials of fixed support normalized
to maximum coefficient modulus one, the integral of
$|P|^{-\delta}$ on the units is bounded uniformly for some
$\delta>0$. In one variable use the geometric tail for each
root above, Gauss multiplicativity and H\"older. In several
variables integrate successively, each time using a coefficient
polynomial containing a coefficient of modulus one. For the
numerator and denominator of $J$ the logarithms of the maximum
coefficient moduli after rescaling are their support functions
at the log moduli, up to bounded errors from fixed coefficients.
Thus the angular mean of $(1+|J|)^{-\delta}$ decays exponentially
by Theorem~\ref{thm:criterion}. Choose a slower exponential
decrease for the reference probability. Invariance follows by
change of variables for multiplicative Haar measure. Its
Jacobian factor is the $[E:\Q_\ell]$th power of the absolute
value of the logarithmic Jacobian, hence one.

\step{Local logarithms}
For a homogeneous component $Q=t^\alpha p(z)$ of $f$, the
Gauss orders of $Q_n$ stay bounded. Indeed they occur among
the prime orders on $A$ by localization. The same holds for
the Laurent coefficient in $z$, since the monomial change
preserves Gauss order. Its exponents are $O(|n|^k)$ by
Proposition~\ref{prop:degree}. On each valuation vector,
rescale to the units and multiply the Laurent coefficient by
a monomial to clear negative exponents. This does not change
its modulus on the units and gives a polynomial of degree
$O(|n|^k)$. The translation estimate gives precompactness of
the normalized centered logarithms there. The Gauss order
changes under rescaling by at most the largest exponent norm
times the sum of the absolute coordinate valuations.
Thus the centered $L^4$ bound and exponential decay control
the tails by H\"older. We obtain precompactness of the log
modulus divided by $|n|^k$ in $L^2$ of the invariant
probability. The same estimates applied to fixed numerators
and denominators give square integrability of $\log|p|$
and each $\log|R_i|$.

Fix this invariant probability for all the components and
define $U,\Pi$ with respect to it. The operator identity
\eqref{eq:sum} holds with the local logarithm. Write
$s=s(\alpha)$ and $\eta=\alpha N^{k-1}/k!$. If $s<k-1$ the
limit at scale $|n|^k$ is zero. For $s=k-1$ we use the first
limit of Lemma~\ref{lem:compactstep}. If $s=k$, boundedness at
this scale forces $\Pi d_s=0$, and \eqref{eq:residual}
determines every accumulation point uniquely. Including the
monomial in $t$ gives \eqref{eq:homlimit} with local absolute
values, since $k$ is even. The solution is unique, so the
limit is linear on the span of the indicated vectors, as in
Proposition~\ref{prop:grading}.

For sums use the automorphism $B^n$ of the $t$ units to
restore the original exponents. On any fixed valuation vector
the fixed-support inverse moment estimate bounds the $L^2$
error from replacing the logarithm by the largest term logarithm,
uniformly in the coefficients. Thus the normalized logarithms
converge locally in measure. The same holds after composition
with $H$ by change of variables. Exhaust $\mathcal O^d$ by
compact subsets of the torus on which $H$ is an isomorphism
onto its image, up to a null set. This gives convergence in
measure on $\mathcal O^d$.

\step{Passage to the Gauss order}
Write $v_n=|n|^{-k}\nu(f_n\circ H)$ and
$b_n=|n|^{-k}\nu_G(f_n\circ H)$. Applying \eqref{eq:gauss}
to the numerator and denominator separately gives
$\|v_n-b_n\|_{L^1(\mathcal O^d)}\le C/(q_E-1)$, with $C$
independent of $E$ by the degree bound. For any $\epsilon>0$,
the set where $|v_n-v_m|\le\epsilon$ has measure tending to
one as $|n|,|m|\to\infty$. Integrating the triangle inequality
on this set gives
\[ \limsup_{|n|,|m|\to\infty}|b_n-b_m|\le\epsilon+2C/(q_E-1) . \]
The $b_n$ are unchanged by extension. Letting $\epsilon$
tend to zero and $q_E$ tend to infinity proves convergence.
The same comparison for two sequences with identical local
limits gives the same limiting Gauss order.\qed

\vspace{.5cm}
\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChapGPT 6.0 Pro and ChatGPT 6.3 Astra to explore proof arguments, draft manuscript, and revise the exposition. 
That author takes full responsibility for the mathematical content.

\bibliographystyle{amsplain}

\begin{thebibliography}{99}

\bibitem{BPS}
J.~I.~Burgos Gil, P.~Philippon and M.~Sombra,
\emph{Height of varieties over finitely generated fields},
\arxiv{1408.3222}.

\bibitem{EKW}
J.~Elizondo, K.~Kurano and K.-i.~Watanabe,
\emph{The total coordinate ring of a normal projective variety},
J. Algebra \textbf{276} (2004), 625--637,
\doi{10.1016/j.jalgebra.2003.07.007}.

\bibitem{Entropy}
J.~Fei, \emph{Mahler entropy of cluster maps and cluster algebras},
\href{https://hexagonmath.org/pdf/2612.01572v1}{Hexagon 2612.01572v1}.

\bibitem{Exp}
J.~Fei, \emph{Exponential Mahler growth of Laurent maps},
\href{https://hexagonmath.org/pdf/2612.05178v1}{Hexagon 2612.05178v1}.

\bibitem{Gap}
J.~Fei, \emph{Mahler measure and the quadratic gap for Laurent maps},
\href{https://hexagonmath.org/pdf/2612.03361v1}{Hexagon 2612.03361v1}.

\bibitem{Star}
J.~Fei, \emph{Symmetric branching via Laurent phenomenon
algebras}, \arxiv{2609.32425}.

\bibitem{FH}
A.~P.~Fordy and A.~N.~W.~Hone,
\emph{Discrete integrable systems and Poisson algebras from cluster maps},
Comm. Math. Phys. \textbf{325} (2014), 527--584, \arxiv{1207.6072}.

\bibitem{FG}
O.~Fujino and Y.~Gongyo, \emph{Log pluricanonical representations
and abundance conjecture}, Compos. Math. \textbf{150} (2014),
593--620, \arxiv{1104.0361}.

\bibitem{GHK}
M.~Gross, P.~Hacking and S.~Keel, \emph{Birational geometry of
cluster algebras}, Algebr. Geom. \textbf{2} (2015), 137--175,
\arxiv{1309.2573}.

\bibitem{Hone}
A.~N.~W.~Hone, \emph{Growth of Mahler measure and algebraic entropy of
dynamics with the Laurent property}, Exp. Math. \textbf{35} (2026), 335--348,
\doi{10.1080/10586458.2025.2470946}, \arxiv{2109.08217}.

\bibitem{LP}
T.~Lam and P.~Pylyavskyy, \emph{Laurent phenomenon algebras},
Camb. J. Math. \textbf{4} (2016), 121--162, \arxiv{1206.2611}.

\bibitem{Milne}
J.~S.~Milne, \href{https://www.jmilne.org/math/xnotes/AVs.pdf}{\emph{Abelian varieties}},
in \emph{Arithmetic Geometry} (Storrs, Conn., 1984),
Springer, New York, 1986, 103--150, corrected version of January 2022.

\bibitem{Pom}
M.~Pompili, \emph{Every finitely generated abelian group is
the class group of a generalized cluster algebra},
J. Algebra \textbf{686} (2026), 566--594, \arxiv{2411.14963}.

\bibitem{W}
J.~W{\l}odarczyk,
\href{https://www.math.purdue.edu/~wlodarcz/singularities/Resolution.pdf}{\emph{Simple Hironaka resolution in characteristic zero}},
J. Amer. Math. Soc. \textbf{18} (2005), 779--822.

\end{thebibliography}

\end{document}